\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Lattices of invariant subspaces of compact operators},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\wb}{\vartriangleleft}

\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}

\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\title[Invariant subspaces of compact operators]{Lattices of invariant subspaces of compact operators}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 47A15; Secondary 06D10, 46B10, 47B07, 47B10, 47L35}
\keywords{invariant subspace, lattice of invariant subspaces, compact operator, quasinilpotent operator, completely distributive lattice, commutative subspace lattice, nest, quasi-reflexive Banach space}

\begin{document}

\begin{abstract}
For a bounded operator $T$ let $\Lat T$ be the lattice of its closed invariant subspaces. A subspace lattice on a Banach space $X$ is a set of closed subspaces that contains $0$ and $X$ and is closed under intersections and closed linear spans. We prove that a separable Banach space $X$ is quasi-reflexive if and only if every completely distributive subspace lattice on $X$ is of the form $\Lat T_1\cap\Lat T_2$ for two compact operators $T_1,T_2$. If $X$ is not quasi-reflexive, then there is a completely distributive subspace lattice on $X$ that is not the lattice of the common invariant subspaces of any finite set of weakly compact operators, and if $X$ contains a copy of $\ell^1$, this is true even for finite sets of bounded operators. On separable quasi-reflexive spaces, for example on separable Hilbert spaces, we also determine the completely distributive subspace lattices that are equal to $\Lat T$ for one compact operator $T$. If $T$ is quasinilpotent, the condition is that the completely join-prime elements of the lattice form a chain and the gaps below them have dimension one. For example, for every $n$ there is a compact operator on $L^2([0,1]^n)$ whose closed invariant subspaces are exactly the spaces $L^2(F)$, where $F$ is a down-set. On every separable Banach space every maximal nest is $\Lat T$ for a nuclear quasinilpotent operator $T$. With the help of operators without nontrivial closed invariant subspaces we also show that a nest on a separable Hilbert space is $\Lat T$ for a bounded operator $T$ if and only if none of its gaps has a finite dimension greater than one. The main step in the construction of the compact operators is an exact formula: if a chain of operators of rank one is longer than the order of nilpotency of the previous operators, then its last vector is a polynomial in the operator, applied to any vector that enters the chain.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on a complex Banach space, and let $\Lat T$ be the lattice of its closed invariant subspaces, ordered by inclusion. We consider the question of which lattices of subspaces are equal to $\Lat T$ for a compact operator $T$, or to the lattice $\Lat T_1\cap\dots\cap\Lat T_k$ of the common invariant subspaces of finitely many compact operators. The question of what the invariant subspaces of a compact operator can look like was the starting point of the work of Laurie \cite{Lau80}, who studied commutative lattices of subspaces that are left invariant by some nonzero compact operator. The classical example is the Volterra operator $(Vf)(t)=\int_0^tf(r)\,dr$ on $L^2[0,1]$, whose closed invariant subspaces are the spaces $\{f:f=0\text{ a.e.\ on }[0,s]\}$, $0\le s\le1$; see \cite{RR73}.

A \emph{subspace lattice} on a Banach space $X$ is a set $\LL$ of closed subspaces of $X$ that contains $0$ and $X$ and is closed under intersections and closed linear spans of arbitrary subsets. A \emph{nest} is a subspace lattice that is totally ordered. A complete lattice is \emph{completely distributive} if arbitrary infima distribute over arbitrary suprema; see Section~\ref{sec:cd}. All nests are completely distributive. The following fact shows that these lattices are natural for our question. A subspace lattice $\LL$ on a Hilbert space is called \emph{commutative} if the orthogonal projections onto its elements commute with each other \cite{Arv74}. A commutative subspace lattice $\LL$ on a separable Hilbert space is completely distributive if and only if the Hilbert--Schmidt operators that leave all elements of $\LL$ invariant are weakly dense in the algebra of all bounded operators with this property \cite{HLM84}.

A Banach space $X$ is \emph{quasi-reflexive} if the canonical image of $X$ in $X^{**}$ has finite codimension \cite{CY57}. All reflexive spaces have this property, and the space of James \cite{Jam51} is quasi-reflexive, but not reflexive.

\begin{mainthm}\label{thmQ}
Let $X\ne0$ be a separable Banach space. The following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item\label{Q1} $X$ is quasi-reflexive.
\item\label{Q2} Every completely distributive subspace lattice on $X$ is equal to $\Lat T_1\cap\Lat T_2$ for two nuclear operators $T_1,T_2$ on $X$.
\item\label{Q3} Every completely distributive subspace lattice on $X$ is equal to $\Lat T_1\cap\dots\cap\Lat T_k$ for finitely many weakly compact operators $T_1,\dots,T_k$ on $X$.
\end{enumerate}
If $X$ is a Hilbert space, then the operators in~\textup{\ref{Q2}} can be chosen in the intersection of the Schatten classes $\cS_p$, $p>0$.
\end{mainthm}

On every separable Banach space a completely distributive subspace lattice is the lattice of the common invariant subspaces of a countable set of operators of rank one; see Section~\ref{sec:necessity}. So the finite number of the operators is essential in Theorem~\ref{thmQ}. The statement~\ref{Q3} is false, for example, for $c_0$, $\ell^1$, $L^1[0,1]$ and $C[0,1]$, and for every Banach space with an unconditional basis that is not reflexive, since these spaces contain a subspace isomorphic to $c_0$ or $\ell^1$ (for the last case see \cite{Jam50}), and closed subspaces of quasi-reflexive spaces are quasi-reflexive \cite{CY57}. On many of these spaces finite sets of arbitrary bounded operators are not sufficient, either.

\begin{mainthm}\label{thmL}
Let $X$ be a separable Banach space that contains a subspace isomorphic to $\ell^1$, for example $\ell^1$, $L^1[0,1]$ or $C[0,1]$. There is a completely distributive subspace lattice $\LL$ on $X$ such that $\LL\ne\Lat T_1\cap\dots\cap\Lat T_k$ for all finite sets $\{T_1,\dots,T_k\}$ of bounded operators on $X$.
\end{mainthm}

The proof uses the space of Argyros and Haydon \cite{AH11}, on which every operator is the sum of a multiple of the identity and a compact operator, and the fact that every separable Banach space is a quotient of $\ell^1$. We do not know whether $c_0$ has the property in Theorem~\ref{thmL}.

The case of one operator depends on the following notions. An element $p$ of a complete lattice $L$ is \emph{completely join-prime} if $p\le\sup S$ for a subset $S$ of $L$ implies that $p\le s$ for some $s\in S$. In this case the supremum $p_*$ of all elements smaller than $p$ is smaller than $p$. If $\LL$ is a subspace lattice and $p\in\LL$ is completely join-prime, we call the quotient space $p/p_*$ the \emph{gap} below $p$. In a nest $\LL$ the completely join-prime elements are the elements $N$ for which there is a greatest element of $\LL$ that is smaller than $N$. The empty set is regarded as a chain.

\begin{mainthm}\label{thmA}
Let $\LL$ be a completely distributive subspace lattice on a separable quasi-reflexive Banach space $X\ne0$, for example on a separable Hilbert space, and let $J$ be the set of its completely join-prime elements. Then $\LL=\Lat T$ for a compact quasinilpotent operator $T$ on $X$ if and only if $J$ is a chain and the gaps below the elements of $J$ have dimension $1$. In this case $T$ can be chosen nuclear, and if $X$ is a Hilbert space, then $T$ can be chosen in $\bigcap_{p>0}\cS_p$.
\end{mainthm}

The separability of $X$ is no restriction: if $\Lat T$ is completely distributive for a compact operator $T$ on a Banach space $X$, then $X$ is separable; see Lemma~\ref{lem:separable}. The necessity of the condition on $J$ is true on all Banach spaces; see Lemma~\ref{lem:necessary}. But the other direction is false for some lattice on every separable Banach space that is not quasi-reflexive; see Theorem~\ref{thm:nqr}. So the equivalence in Theorem~\ref{thmA} is true for all completely distributive subspace lattices on a separable Banach space $X\ne0$ if and only if $X$ is quasi-reflexive. For a given lattice $\LL$ on a separable Banach space for which $J$ is a chain and the gaps have dimension $1$ weaker conditions are sufficient; see Lemma~\ref{lem:codim} and Theorem~\ref{thm:generic}. For example, it is sufficient that $K+K'$ is closed for all $K,K'\in\LL$, or that $J$ contains no sequence $t_1<t_2<\cdots$ such that for every $i$ no element of $J$ lies between $t_i$ and $t_{i+1}$.

A nest is \emph{maximal} if it is not contained in a larger nest; this means that all its gaps have dimension $1$. By a theorem of Aronszajn and Smith \cite{AS54} every compact operator on a Banach space of dimension at least $2$ has a nontrivial closed invariant subspace. So a nest that is equal to $\Lat T$ for a compact operator $T$ is maximal. The sum of two elements of a nest is the larger one, and so it is closed. Hence the converse is also true on all separable Banach spaces.

\begin{maincor}\label{corB}
Every maximal nest of closed subspaces of a separable Banach space $X\ne0$ is equal to $\Lat T$ for a nuclear quasinilpotent operator $T$ on $X$. If $X$ is a Hilbert space, then $T$ can be chosen in $\bigcap_{p>0}\cS_p$.
\end{maincor}

If a completely distributive subspace lattice $\LL$ on a separable Banach space $X\ne0$ has no completely join-prime elements, then $\LL=\Lat T$ for a nuclear quasinilpotent operator $T$, also by Theorem~\ref{thm:generic}. For example, let $n\ge1$. A \emph{down-set} of $[0,1]^n$ is a subset that contains, with each element $x$, all $y\in[0,1]^n$ with $y_i\le x_i$ for all $i$. There is a compact quasinilpotent operator $T$ on $L^2([0,1]^n)$ whose closed invariant subspaces are exactly the spaces
\begin{equation}\label{eq:downsets}
L^2(F)=\{f\in L^2([0,1]^n):f=0\text{ a.e.\ outside }F\},\qquad F\text{ a down-set of }[0,1]^n;
\end{equation}
see Example~\ref{ex:cube}. For $n=1$ the adjoint of the Volterra operator has this property.

The next theorem describes the completely distributive lattices $\Lat T$ of all compact operators $T$ on separable quasi-reflexive spaces.

\begin{mainthm}\label{thmD}
Let $\LL$ be a completely distributive subspace lattice on a separable quasi-reflexive Banach space $X\ne0$. Then $\LL=\Lat T$ for a compact operator $T$ on $X$ if and only if the gaps below the completely join-prime elements of $\LL$ have dimension $1$ and $\LL$ is isomorphic to a product
\[
L_0\times\prod_{n\in A}C_n ,
\]
where $A$ is a countable set, which may be empty, the $C_n$ are finite chains with at least two elements, and $L_0$ is a complete lattice, which may have only one element, whose completely join-prime elements form a chain. In this case $T$ can be chosen nuclear, and if $X$ is a Hilbert space, then $T$ can be chosen in $\bigcap_{p>0}\cS_p$.
\end{mainthm}

In the proof the chains $C_n$ belong to the eigenvalues of $T$ that are different from $0$. As a consequence we determine the completely distributive lattices that are isomorphic to $\Lat T$ for a compact operator $T$. A subset $D$ of a complete lattice $L$ is \emph{join-dense} if every element of $L$ is the supremum of a subset of $D$.

\begin{maincor}\label{corE}
Let $L$ be a completely distributive lattice with at least two elements.
\begin{enumerate}[label=(\alph*)]
\item\label{corEa} $L$ is isomorphic to $\Lat T$ for a compact quasinilpotent operator $T$ on a Banach space if and only if $L$ has a countable join-dense subset and the completely join-prime elements of $L$ form a chain.
\item\label{corEb} $L$ is isomorphic to $\Lat T$ for a compact operator $T$ on a Banach space if and only if $L$ has a countable join-dense subset and is isomorphic to a product as in Theorem~\textup{\ref{thmD}}.
\end{enumerate}
In both cases $T$ can be chosen on a Hilbert space.
\end{maincor}

\subsection*{Bounded operators on Hilbert spaces}
Let $T$ be a bounded operator on a Hilbert space such that $\Lat T$ is completely distributive. Then every gap below a completely join-prime element of $\Lat T$ has dimension $1$ or infinite dimension, because an operator on a space of finite dimension at least $2$ has an eigenvector. Gaps of infinite dimension do occur, since there are operators on $\ell^2$ without nontrivial closed invariant subspaces \cite{A5}. We combine such operators with the compact operators from the proof of Theorem~\ref{thmA}.

\begin{mainthm}\label{thmG}
Let $\LL$ be a completely distributive commutative subspace lattice on a separable Hilbert space $\HH\ne0$, and let $J$ be the set of its completely join-prime elements. Then $\LL=\Lat T$ for a quasinilpotent operator $T$ on $\HH$ if and only if the gaps below the elements of $J$ have dimension $1$ or infinite dimension and the elements of $J$ whose gap has dimension $1$ form a chain.
\end{mainthm}

In a nest the condition about the chain is always satisfied. So we can determine the nests that are equal to $\Lat T$ for a bounded operator $T$ on a Hilbert space.

\begin{maincor}\label{corH}
Let $\NN$ be a nest of closed subspaces of a Hilbert space $\HH\ne0$. There is a bounded operator $T$ on $\HH$ with $\Lat T=\NN$ if and only if $\HH$ is separable and no gap below a completely join-prime element of $\NN$ has a finite dimension greater than $1$. In this case $T$ can be chosen quasinilpotent.
\end{maincor}

By a theorem of Longstaff \cite{Lon74} every nest on a separable Hilbert space is of the form $\Lat T_1\cap\Lat T_2$. So Corollary~\ref{corH} describes the nests for which one operator is sufficient. On $\ell^1$ the condition about the dimensions of the gaps is not sufficient; see Remark~\ref{ex:few}.

\subsection*{Relation to earlier work}
For Hilbert spaces Corollary~\ref{corB}, without the statement on Schatten classes, was announced in a preprint of Z.~He \cite{He26}, which uses canonical systems and whose record has been removed from Zenodo. Our proof is different and does not use that preprint. Maximal chains of invariant subspaces are a main tool in the theory of compact quasinilpotent operators on Hilbert spaces, which are also called Volterra operators; see \cite{GK70,Bro71}. The question of which chains are isomorphic to $\Lat T$ for some operator $T$ is a classical one \cite{RR73}. For compact operators the following cases were known: the interval $[0,1]$ (the Volterra operator), the chain $\{0,1,2,\dots\}\cup\{\infty\}$ and its dual (compact weighted shifts \cite{Don57}), and other chains that are built from these; see \cite{Ros70,HL80,BD84,Hou85,Hou87}, where also operators that are not compact are considered. All nests on separable infinite-dimensional Hilbert spaces that have no gaps are similar to each other by a theorem of Larson \cite{Lar85}, so for them one can use the Volterra operator. For maximal nests on Hilbert spaces that are generated by their one-dimensional gaps Corollary~\ref{corB} is \cite[Lemma~10.2]{Tom26}, up to the statement on Schatten classes. The method of that lemma, in which the parameters of the operator are chosen one after the other by compactness, is also used here, in the form of an argument with Baire's theorem.

On every separable Banach space of infinite dimension there are unicellular weighted shifts by a theorem of Grabiner \cite{Gra75}. Elliott and Yahaghi \cite{EY05} constructed for every chain of closed subspaces of a separable Banach space a nuclear operator that maps each of these subspaces onto a dense subspace of itself and induces injective operators on the quotient spaces. Such an operator can have further closed invariant subspaces.

Longstaff \cite{Lon75} proved that every completely distributive subspace lattice on a Hilbert space is of the form $\bigcap\{\Lat R:R\in\mathcal R\}$, where $\mathcal R$ is a set of operators of rank one. Longstaff \cite{Lon74,Lon75b} also studied the question of which algebras of the form $\{A:\LL\subseteq\Lat A\}$ are finitely generated as weakly closed algebras. In the first paper it is proved that two operators are sufficient if $\LL$ is a nest on a separable Hilbert space, and in the second one this is generalized to direct products of countably many nests. So a nest on a separable Hilbert space is always of the form $\Lat T_1\cap\Lat T_2$. If $\LL$ is a commutative completely distributive subspace lattice on a separable Hilbert space, then the results of \cite{HLM84} give two operators with $\LL=\Lat T_1\cap\Lat T_2$, where $T_1$ is a self-adjoint operator that generates a suitable maximal abelian von Neumann algebra and $T_2$ is a Hilbert--Schmidt operator; if this algebra is atomic, then $T_1$ can be chosen compact, too. In finite dimension two generators of incidence algebras are known \cite{LR00}. As far as we know, Theorem~\ref{thmQ} is new apart from these cases.

The quasi-reflexivity of $X$ enters the proofs through the intersections of subspaces: the annihilator of an intersection of closed subspaces can be much larger than the closure of the sum of their annihilators. For the spaces that are not quasi-reflexive we use a theorem of Davis and Johnson \cite{DJ73} on basic sequences. For another property of the intersection of closed subspaces that is related to quasi-reflexive spaces see \cite{DG13}.

If compactness is not required, then a completely distributive lattice with at least two elements is isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$ if and only if it has a countable join-dense subset; see \cite[Theorem~B]{Tom26c}, where a countable basis is used, which is the same condition for these lattices. The operators there have only infinite-dimensional gaps, and their construction goes back to the recent examples of operators on $\ell^2$ without nontrivial closed invariant subspaces \cite{A5}. In the present paper only Section~\ref{sec:infinite} depends on such operators.

Some cases of Theorem~\ref{thmG} and Corollary~\ref{corH} were known. The dimensions of the gaps for bounded operators were studied in \cite{Tom26}. By \cite[Theorem~10.1]{Tom26} Theorem~\ref{thmG} is true if $\HH$ is generated by the gaps of $\LL$; in this case $\LL$ is isomorphic to the lattice of all down-sets of a countable partially ordered set. For a nest without gaps of dimension $1$ one can combine \cite[Theorem~A]{Tom26c}, where all gaps have infinite dimension, with a theorem of Davidson \cite{Dav84}: two nests on separable Hilbert spaces are similar if and only if there is an order isomorphism between them that preserves the dimensions of the gaps. Gaps of dimension $1$ at the ends of such a nest can be added with the constructions in \cite{BD84,Hou85}. The general case, for example for nests in which gaps of dimension $1$, gaps of infinite dimension and parts without gaps are mixed in an arbitrary way, is new, as far as we know. The proof of Theorem~\ref{thmG} does not distinguish these cases. It uses the lemmas of \cite{Tom26} about single operators without nontrivial closed invariant subspaces, and it also gives a shorter proof of the main part of \cite[Theorem~10.1]{Tom26}. For the dimensions of the gaps and the eigenvalues of operators with a finite lattice of invariant subspaces see \cite{Tom26b}.

\subsection*{The idea of the proof}
Let $\LL$ be a completely distributive subspace lattice, and suppose for simplicity that $\LL$ has no completely join-prime elements. We consider operators of rank one $u\otimes v:x\mapsto\ip xvu$ that leave all elements of $\LL$ invariant. All finite sums of such operators are nilpotent. The operator $T$ is the sum of a sequence of finite sums of this kind. Suppose that $T_0$ is the sum of the first ones, and that $T_0^q=0$. We add a chain
\[
B=\beta_0\,w_1\otimes v+\beta_1\,w_2\otimes w_1^*+\dots+\beta_{k-1}\,w_k\otimes w_{k-1}^*+\beta_k\,u\otimes w_k^*
\]
with small numbers $\beta_i>0$ and with $k\ge q$. It leads from $v$ through the vectors $w_1,\dots,w_k$ to $u$, and it is chosen such that $T_0w_i=0$ and the functionals $w_i^*$ vanish on the range of $T_0$. Let $S=T_0+B$ and $\ip xv\ne0$. For large $j$ we have $T_0^jx=0$, and so only the paths that leave the chain at its end contribute to $S^jx$. We shall see that $S^jx$, for a suitable $j$ and up to a factor, is $u$ plus a linear combination of $T_0u,T_0^2u,\dots$, and that $u$ is exactly equal to $f(S)x$ for a polynomial $f$ (Lemma~\ref{lem:exact}). If all later summands are sufficiently small, then $f(T)x$ is close to $u$. In this way we see that every closed invariant subspace of $T$ on which $v$ does not vanish contains $u$. This is applied to a dense set of pairs $(u,v)$. We formulate this construction with Baire's theorem (Proposition~\ref{prop:category}).

The completely join-prime elements must be treated separately, because their gaps do not leave room for long chains. For them we construct a biorthogonal system of vectors $e_\alpha$ and functionals $g_\alpha$ that is adapted to the lattice (Theorem~\ref{thm:system}). The assumption that $X$ is quasi-reflexive is used only here. In Theorem~\ref{thmQ} the operator $T_2$ is of the form $\sum_\alpha\lambda_\alpha\,e_\alpha\otimes g_\alpha$ with different eigenvalues $\lambda_\alpha$, and $T_1$ is the sum of a generic operator as above and of a small operator that connects the vectors $e_\alpha$ with each other. If the completely join-prime elements form a chain with gaps of dimension $1$, then the second operator is not necessary.

If $X$ is not quasi-reflexive, then we construct a lattice $\LL$ on $X$ such that for finitely many weakly compact operators that leave all elements of $\LL$ invariant there is always a common invariant subspace of dimension $1$ that does not belong to $\LL$. Theorem~\ref{thmL} follows from this by a simple argument with quotient spaces.

For Theorem~\ref{thmG} we decompose $\HH$ into the infinite-dimensional gaps $G_1,G_2,\dots$ of $\LL$ and a space $\HH_c$. On $\HH_c$ the lattice $\LL$ induces a lattice as in Theorem~\ref{thmA}, and we use a compact operator that belongs to it. On $G_n$ we use an operator $A_n$ without nontrivial closed invariant subspaces, and we connect these spaces by small operators of rank one, as the lattice allows. The rates of decay of the powers are very different: those of $A_n$ decay much faster than those of $A_1,\dots,A_{n-1}$, and those of the compact operator decay faster than all of them. The main step is Lemma~\ref{lem:insert}, which describes what happens to the lattice of an operator with fast decaying powers if one infinite-dimensional gap is inserted. We apply it successively to $G_1,G_2,\dots$ and see that every closed invariant subspace is the sum of a subspace of $\HH_c$ and of some of the spaces $G_n$.

\subsection*{Conventions}
Banach spaces are complex, and operators are bounded and linear. For a Banach space $X$ and $x\in X$, $v\in X^*$ we write $\ip xv$ for $v(x)$. If $X$ is a Hilbert space, then $\ip xv$ is the inner product, which is linear in $x$, and $v\in X$. Only in Section~\ref{sec:functionals} we write $\ip xv=v(x)$ with $v\in X^*$ for Hilbert spaces, too; the functionals $g_\alpha$ in Theorem~\ref{thm:system} are then identified with vectors of $X$ by the theorem of Riesz. The operator $x\mapsto\ip xvu$ is denoted by $u\otimes v$. The annihilator of a subspace $K$ of $X$ in $X^*$, or the orthogonal complement of $K$ if $X$ is a Hilbert space, is $K^\perp$. For $p>0$ and a compact operator $A$ on a Hilbert space let $\|A\|_p=(\sum_js_j(A)^p)^{1/p}$, where $s_1(A)\ge s_2(A)\ge\cdots$ are the singular numbers of $A$; the Schatten class $\cS_p$ consists of all $A$ with $\|A\|_p<\infty$. An operator on a Banach space is nuclear if it is of the form $\sum_iu_i\otimes v_i$ with $\sum_i\|u_i\|\|v_i\|<\infty$, and its nuclear norm is the infimum of these sums. For subspaces $K,K'$ we write $K\le K'$ instead of $K\subseteq K'$ when they are considered as elements of a subspace lattice. In a complete lattice the least and the greatest element are $0$ and $1$, and $\sup\emptyset=0$.

\section{Completely distributive lattices and operators of rank one}\label{sec:cd}

\subsection{The relation \texorpdfstring{$\wb$}{<|}}
Let $L$ be a complete lattice. For $a,b\in L$ we write $a\wb b$ if for every subset $S$ of $L$ with $b\le\sup S$ there is $s\in S$ with $a\le s$. So $p$ is completely join-prime if and only if $p\wb p$. For $a\in L$ let
\[
a_-=\sup\{c\in L:a\not\le c\}.
\]
We have
\begin{equation}\label{eq:minus}
a\wb b\iff b\not\le a_-,\qquad a\not\le c\ \Rightarrow\ c\le a_-,\qquad a\le b\ \Rightarrow\ a_-\le b_- .
\end{equation}
The second and the third statement are clear. If $b\not\le a_-$ and $b\le\sup S$, then $s\not\le a_-$ for some $s\in S$, and hence $a\le s$. If $b\le a_-$, then the set $\{c:a\not\le c\}$ shows that $a\wb b$ is false. Moreover
\begin{equation}\label{eq:wb}
a\wb b\ \Rightarrow\ a\le b,\qquad a'\le a\wb b\le b'\ \Rightarrow\ a'\wb b' .
\end{equation}
In particular, $a\le a_-$ if $a$ is not completely join-prime. If $p$ is completely join-prime, then $p\not\le p_-$, and $p_*=p\wedge p_-$ is the greatest element that is smaller than $p$.

The lattice $L$ is \emph{completely distributive} if $\inf_{i\in I}\sup F_i=\sup_\varphi\inf_{i\in I}\varphi(i)$ for every family $(F_i)_{i\in I}$ of nonempty subsets of $L$, where $\varphi$ runs through all maps with $\varphi(i)\in F_i$ for all $i\in I$. The following facts are due to Raney \cite{Ran53}.

\begin{lemma}\label{lem:raney}
A complete lattice $L$ is completely distributive if and only if $b=\sup\{a\in L:a\wb b\}$ for all $b\in L$. In this case the following is true: if $a\wb b$, there is $c\in L$ with $a\wb c\wb b$.
\end{lemma}

\begin{proof}
Let $L$ be completely distributive and $b\in L$, $b\ne0$. Let $I$ be the set of all $F\subseteq L$ with $\sup F\ge b$. These sets are not empty, and $\{b\}\in I$. Complete distributivity for the family $(F)_{F\in I}$ shows that $b$ is the supremum of the elements $\inf_{F\in I}\varphi(F)$ with $\varphi(F)\in F$ for all $F\in I$, and these elements $a$ satisfy $a\wb b$. Conversely, suppose that the condition holds, let $(F_i)_{i\in I}$ be a family of nonempty subsets, $b=\inf_i\sup F_i$ and $a\wb b$. For every $i$ there is $\varphi(i)\in F_i$ with $a\le\varphi(i)$. So $a\le\inf_i\varphi(i)$, and $b\le\sup_\varphi\inf_i\varphi(i)$. The other inequality is clear.

If we apply the condition twice, we see that $b$ is the supremum of all $d\in L$ for which there is $c$ with $d\wb c\wb b$. So $a\wb b$ implies $a\le d\wb c\wb b$ for some of these elements.
\end{proof}

For example, every complete chain is completely distributive: if $a<b$, then $a\wb b$, and if $b\ne\sup\{a:a<b\}$, then $b\wb b$.

\subsection{Strict operators of rank one}
In the following $\LL$ is a subspace lattice on a Banach space $X\ne0$. For $x\in X$ let $N_x$ be the smallest element of $\LL$ that contains $x$. By~\eqref{eq:minus} we have for $K\in\LL$
\begin{equation}\label{eq:nx}
x\notin K_-\iff N_x\not\le K_-\iff K\wb N_x .
\end{equation}
We call an operator $u\otimes v$ \emph{strict} if there are $K',K\in\LL$ with
\begin{equation}\label{eq:strict}
K'\le K,\qquad K'\le K_-,\qquad u\in K',\qquad v\in(K_-)^\perp ,
\end{equation}
and we denote the linear span of the strict operators by $\cF=\cF(\LL)$. If $K$ is not completely join-prime, then the condition $K'\le K_-$ follows from $K'\le K$.

\begin{lemma}\label{lem:strict}
Every $R\in\cF$ is nilpotent, and $RN\subseteq N$ for all $N\in\LL$. If $R$ is a linear combination of $m$ strict operators, then $R^{m+1}=0$.
\end{lemma}

\begin{proof}
Let $u\otimes v$, $K'$, $K$ be as in~\eqref{eq:strict} and $N\in\LL$. If $K\le N$, then $u\in N$. If $K\not\le N$, then $N\le K_-$, and $v$ vanishes on $N$. So $N$ is invariant.

Let $R=\sum_{i=1}^mu_i\otimes v_i$ with strict operators $u_i\otimes v_i$ that belong to the pairs $(K_i',K_i)$. If $R^{m+1}\ne0$, then there are indices $i_1,\dots,i_{m+1}$ with $\ip{u_{i_a}}{v_{i_{a+1}}}\ne0$ for $1\le a\le m$, and two of them are equal. So there are $h\ge1$ and indices $i_1,\dots,i_h,i_{h+1}=i_1$ with this property for $1\le a\le h$. Since $u_{i_a}\in K'_{i_a}$ and $v_{i_{a+1}}$ vanishes on $(K_{i_{a+1}})_-$, we have $K'_{i_a}\not\le(K_{i_{a+1}})_-$ and hence $K_{i_{a+1}}\le K'_{i_a}$ by~\eqref{eq:minus}. So
\[
K_{i_1}\ge K'_{i_1}\ge K_{i_2}\ge K'_{i_2}\ge\dots\ge K_{i_h}\ge K'_{i_h}\ge K_{i_1},
\]
and all these elements are equal. Hence $K'_{i_1}=K'_{i_2}\le(K_{i_2})_-$, where $i_2=i_1$ if $h=1$, and this is a contradiction.
\end{proof}

\section{Long chains of operators of rank one}\label{sec:chains}

Let $\LL$ be a subspace lattice on a Banach space $X\ne0$. We call a set $\cW\subseteq\LL\times\LL$ \emph{divisible} if all $(K',K)\in\cW$ have the following properties.
\begin{enumerate}[label=(W\arabic*)]
\item\label{w1} $K'\le K$ and $K'\le K_-$.
\item\label{w2} There is $Z\in\LL$ with $(K',Z)\in\cW$ and $(Z,K)\in\cW$.
\item\label{w3} If $E$ is a finite-dimensional subspace of $X$, then $K\not\subseteq K'_-+E$.
\end{enumerate}
An operator $u\otimes v$ is called a \emph{$\cW$-operator} if there is $(K',K)\in\cW$ with $u\in K'$ and $v\in(K_-)^\perp$. By~\ref{w1} such operators are strict.

\begin{lemma}\label{lem:chain}
Let $\cW$ be divisible, $(N',N)\in\cW$, $u\in N'$, $v\in(N_-)^\perp$, $T_0\in\cF$ and $k\ge1$. There are $w_1,\dots,w_k\in X$ and $w_1^*,\dots,w_k^*\in X^*$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{ch1} The operators $w_1\otimes v$, $w_{i+1}\otimes w_i^*$ for $1\le i<k$, and $u\otimes w_k^*$ are $\cW$-operators.
\item\label{ch2} $\ip{w_i}{w_j^*}=\delta_{ij}$, $T_0w_i=0$, $\ip{w_i}v=0$ and $\ip u{w_i^*}=0$ for all $i,j$, and $w_i^*$ vanishes on the range of $T_0$. Moreover $\ip{T_0^au}v=0$ for all $a\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\ref{w2} there are elements $N=K_0,K_0',K_1,K_1',\dots,K_k,K_k'=N'$ of $\LL$ such that $(K_i',K_i)\in\cW$ for $0\le i\le k$ and $(K_i,K_{i-1}')\in\cW$ for $1\le i\le k$. They form a decreasing sequence by~\ref{w1}. We choose
\[
w_i\in K_{i-1}',\qquad w_i^*\in((K_i)_-)^\perp\qquad(1\le i\le k).
\]
Then~\ref{ch1} is satisfied. Since $w_i$ and $T_0^au$ belong to $K_0'\le N_-$, we have $\ip{w_i}v=0$ and $\ip{T_0^au}v=0$. For the other conditions we choose $w_1,w_1^*,w_2,w_2^*,\dots$ one after the other. Suppose that $w_j$ and $w_j^*$ are known for $j<i$. Let $G$ be the set of all $w\in K_{i-1}'$ with $T_0w=0$ and $\ip w{w_j^*}=0$ for $j<i$, and let $E$ be the linear span of the range of $T_0$ and of $u,w_1,\dots,w_{i-1}$. The space $E$ has finite dimension, and $G$ has finite codimension in $K_{i-1}'$. So $G\not\subseteq(K_i)_-+E$ by~\ref{w3} for the pair $(K_i,K_{i-1}')$. Let $w_i\in G$ with $w_i\notin(K_i)_-+E$. Since this space is closed, there is $w_i^*\in X^*$ that vanishes on it and satisfies $\ip{w_i}{w_i^*}=1$. These vectors have the required properties.
\end{proof}

The next lemma is the main step of the paper.

\begin{lemma}\label{lem:exact}
Let $T_0$ be an operator on $X$ with $T_0^q=0$, let $k\ge q\ge1$, and let $u,w_1,\dots,w_k\in X$ and $v,w_1^*,\dots,w_k^*\in X^*$ satisfy the conditions in Lemma~\textup{\ref{lem:chain}\ref{ch2}}. Let $\beta_0,\dots,\beta_k\in\C\setminus\{0\}$ and
\[
S=T_0+\beta_0\,w_1\otimes v+\sum_{i=1}^{k-1}\beta_i\,w_{i+1}\otimes w_i^*+\beta_k\,u\otimes w_k^* .
\]
For $x\in X$ let $c_a(x)=\ip{T_0^ax}v$, $0\le a<q$, and $d_i(x)=\ip x{w_i^*}$, $1\le i\le k$.
\begin{enumerate}[label=(\alph*)]
\item\label{ex1} For $j\ge q$ the vector $S^jx$ depends only on the numbers $c_a(x)$, $0\le a<q$, and $d_i(x)$, $1\le i\le k$.
\item\label{ex2} If $\ip xv\ne0$, then there is a polynomial $f$ that is divisible by $z^q$ and satisfies $f(S)x=u$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $w_{k+1}=u$. The conditions show that $Sw_i=\beta_iw_{i+1}$ for $1\le i\le k$ and that $S^su=T_0^su$ for $s\ge0$. Hence
\begin{equation}\label{eq:run}
S^{k+1-i+s}w_i=\beta_i\cdots\beta_k\,T_0^su\qquad(1\le i\le k,\ s\ge0).
\end{equation}
Let $x\in X$, $c_a=c_a(x)$ for $a<q$, $c_a=0$ for $a\ge q$, and $d_i=d_i(x)$. We have $Sx=T_0x+\beta_0c_0w_1+\sum_id_iSw_i$ and $S(T_0^ax)=T_0^{a+1}x+\beta_0c_aw_1$ for $a\ge1$. By induction
\begin{equation}\label{eq:powers}
S^jx=T_0^jx+\beta_0\sum_{a=0}^{j-1}c_a\,S^{j-1-a}w_1+\sum_{i=1}^kd_i\,S^jw_i\qquad(j\ge1).
\end{equation}
This proves~\ref{ex1}. Let $c_0=\ip xv\ne0$, and let $r<q$ be the greatest index with $c_r\ne0$. Let $s\ge0$ and $j=k+1+r+s$. Then $T_0^jx=0$. By~\eqref{eq:run} we have $S^{j-1-a}w_1=\beta_1\cdots\beta_kT_0^{r-a+s}u$ for $0\le a\le r$ and $S^jw_i=\beta_i\cdots\beta_kT_0^{r+i+s}u$. So~\eqref{eq:powers} shows that
\[
S^{k+1+r+s}x=T_0^s\,P(T_0)u,\qquad P(z)=\beta_0\cdots\beta_k\sum_{a=0}^rc_az^{r-a}+\sum_{i=1}^kd_i\,\beta_i\cdots\beta_k\,z^{r+i} .
\]
The constant term $\beta_0\cdots\beta_kc_r$ of $P$ is not $0$. Since $T_0^q=0$, there is a polynomial $g(z)=\sum_{s<q}g_sz^s$ such that $g(z)P(z)-1$ is divisible by $z^q$, and
\[
u=g(T_0)P(T_0)u=\sum_{s<q}g_s\,S^{k+1+r+s}x .
\]
So $f(z)=z^{k+1+r}g(z)$ has the required properties.
\end{proof}

\section{A category argument}\label{sec:category}

Let $X$ be separable. In this section $\mathcal E$ is one of the following two spaces: the space of all nuclear operators on $X$ with the nuclear norm, or, if $X$ is a Hilbert space, the space $\bigcap_{p>0}\cS_p$ with the metric
\[
d(A,B)=\sum_{n\ge1}2^{-n}\min\bigl(1,\|A-B\|_{1/n}^{1/n}\bigr).
\]
Here we use that $\|A+B\|_p^p\le\|A\|_p^p+\|B\|_p^p$ for $0<p\le1$; see \cite{McC67}. In both cases $\mathcal E$ is a complete metric space in which the vector space operations are continuous, it consists of compact operators, convergence in $\mathcal E$ implies convergence in the operator norm, and the map $(u,v)\mapsto u\otimes v$ from $X\times X^*$ to $\mathcal E$ is continuous with respect to the norms of $X$ and $X^*$. For a linear subspace $\cF_0$ of $\cF=\cF(\LL)$ let $\cK(\cF_0)$ be the closure of $\cF_0$ in $\mathcal E$. For Section~\ref{sec:infinite} we need operators whose powers decay as fast as we like. So let $\mathbf r=(r_1,r_2,\dots)$ be a sequence with $0<r_s\le\infty$ for all $s$, let $\cF_0^{\mathbf r}$ be the set of all $R\in\cF_0$ with $\|R^s\|<r_s$ for all $s\ge1$, and let $\cK(\cF_0,\mathbf r)$ be its closure in $\mathcal E$. This is a closed subset of $\cK(\cF_0)$ that contains $0$, and $\|T^s\|\le r_s$ for all $T\in\cK(\cF_0,\mathbf r)$ and $s\ge1$. If $r_s=\infty$ for all $s$, then $\cK(\cF_0,\mathbf r)=\cK(\cF_0)$. In all other sections it is sufficient to consider this case.

\begin{lemma}\label{lem:kk}
Every $T\in\cK(\cF)$ is compact and quasinilpotent, and $TN\subseteq N$ for all $N\in\LL$.
\end{lemma}

\begin{proof}
Let $T_j\in\cF$ with $T_j\to T$. The operator $T$ is compact. If it is not quasinilpotent, it has an eigenvalue $\lambda\ne0$. Let $\Gamma$ be a circle around $\lambda$ that does not contain or surround $0$ or other points of the spectrum of $T$. The Riesz projections of $T_j$ that belong to $\Gamma$ converge to the one of $T$, which is not $0$. This is impossible, since $T_j$ is nilpotent. The last statement follows from Lemma~\ref{lem:strict}.
\end{proof}

\begin{proposition}\label{prop:category}
Let $\cW\subseteq\LL\times\LL$ be divisible, let $\cF_0$ be a linear subspace of $\cF$ that contains all $\cW$-operators, let $\mathbf r$ be as above, and let $\cK=\cK(\cF_0,\mathbf r)$. There is a dense $G_\delta$ subset $\mathcal G$ of $\cK$ such that for all $T\in\mathcal G$, $M\in\Lat T$ and $(K',K)\in\cW$ the following is true: if $M\not\subseteq K_-$, then $K'\subseteq M$.
\end{proposition}

\begin{proof}
Let $\mathcal Q$ be the set of all $(u,v)\in X\times X^*$ for which $u\otimes v$ is a $\cW$-operator with $u\in K'$, $v\in(K_-)^\perp$ and $(K',K)\in\cW$. For $j\ge1$ the ball $\{v\in X^*:\|v\|\le j\}$ is metrizable and separable in the weak* topology. So there is a countable subset $\{(u_t,v_t):t\in A\}$ of $\mathcal Q$ such that for every $(u,v)\in\mathcal Q$, $x\in X$ and $\varepsilon>0$ there is $t\in A$ with $\|u_t-u\|<\varepsilon$ and $|\ip x{v_t-v}|<\varepsilon$. For $t\in A$ and $n\ge1$ let
\[
X_{t,n}=\{x\in X:\|x\|\le1,\ |\ip x{v_t}|\ge\tfrac1n\},
\]
and let $\mathcal U_{t,n}$ be the set of all $T\in\cK$ for which there is a finite set $\Pi$ of polynomials without constant term such that
\[
\sup_{x\in X_{t,n}}\min_{f\in\Pi}\|f(T)x-u_t\|<\tfrac1n .
\]
This set is open in $\cK$, because $f(T)$ depends continuously on $T$ in the operator norm.

We show that $\mathcal U_{t,n}$ is dense. A given nonempty open subset of $\cK$ contains some $T_0\in\cF_0^{\mathbf r}$. Let $T_0^q=0$, $q\ge1$. We apply Lemma~\ref{lem:chain} to $u=u_t$, $v=v_t$ and $k=q$, and define $S$ as in Lemma~\ref{lem:exact}. By Lemma~\ref{lem:chain}\ref{ch1} $S\in\cF_0$, and $S$ is a linear combination of $m$ strict operators, where $m$ does not depend on the numbers $\beta_i$. So $S^{m+1}=0$ by Lemma~\ref{lem:strict}. If the numbers $\beta_i$ are sufficiently small, then $S$ belongs to the given open set, and $\|S^s\|<r_s$ for $1\le s\le m$, because this is true for $T_0$. So $S\in\cF_0^{\mathbf r}$. Let $\ell(x)=(c_0(x),\dots,c_{q-1}(x),d_1(x),\dots,d_k(x))$ for $x\in X$. If $f$ is divisible by $z^q$, then $f(S)x=\Phi_f(\ell(x))$ with a linear map $\Phi_f$ from the finite-dimensional space $\ell(X)$ to $X$. The closure of $\ell(X_{t,n})$ is a compact subset of $\ell(X)$, and $|c_0|\ge\frac1n$ on this set. So by Lemma~\ref{lem:exact}\ref{ex2} for each of its points $\ell_0$ there is a polynomial $f$ that is divisible by $z^q$ and satisfies $\Phi_f(\ell_0)=u_t$, and then $\|\Phi_f(\ell)-u_t\|<\frac1{2n}$ for all $\ell$ in a neighbourhood of $\ell_0$. By compactness there is a finite set $\Pi$ as required, and $S\in\mathcal U_{t,n}$.

By Baire's theorem the intersection $\mathcal G$ of all sets $\mathcal U_{t,n}$ is a dense $G_\delta$ subset of $\cK$. Let $T\in\mathcal G$, $M\in\Lat T$, $(K',K)\in\cW$ and $M\not\subseteq K_-$. There are $x\in M$ with $\|x\|\le1$ and $v\in(K_-)^\perp$ with $\ip xv\ne0$. Let $u\in K'$ and $0<\varepsilon<|\ip xv|$. We choose $t\in A$ with $\|u_t-u\|<\varepsilon$ and $|\ip x{v_t-v}|<\varepsilon$. Then $\ip x{v_t}\ne0$, and $x\in X_{t,n}$ for all large $n$. So $\dist(u_t,M)<\frac1n$ for all large $n$, and $u_t\in M$. Since $\varepsilon$ is arbitrary, $u\in M$.
\end{proof}

Every $M\in\Lat T$ in Proposition~\ref{prop:category} is invariant under all $\cW$-operators: if $x\in M$, $u\in K'$, $v\in(K_-)^\perp$ and $\ip xv\ne0$, then $x\notin K_-$ and $u\in M$.

\section{The divisible part of an element}\label{sec:divisible}

In Sections~\ref{sec:divisible} to~\ref{sec:proofA} $\LL$ is a completely distributive subspace lattice on a separable Banach space $X\ne0$, and $J$ is the set of its completely join-prime elements. In this section and in the next two sections $J$ can be any partially ordered set, and the gaps can have any dimension; Sections~\ref{sec:functionals} and~\ref{sec:two} need only the condition~\eqref{eq:dense}.

Let $\cW$ be the set of all $(K',K)\in\LL\times\LL$ for which there is a map $\iota:\mathbb Q\to\LL$ such that
\begin{equation}\label{eq:iota}
K'\le\iota(s)\wb\iota(t)\le K\quad\text{and}\quad\iota(s)\ne\iota(t)\qquad\text{for all }s<t\text{ in }\mathbb Q .
\end{equation}

\begin{lemma}\label{lem:wdiv}
\begin{enumerate}[label=(\alph*)]
\item\label{wd1} The set $\cW$ is divisible. If $(K',K)\in\cW$ and $K\le N\in\LL$, then $(K',N)\in\cW$.
\item\label{wd2} If $Q'\wb Q$ in $\LL$ and no $p\in J$ satisfies $Q'\le p\le Q$, then $(Q',Q)\in\cW$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The second statement is clear. Let $(K',K)\in\cW$, and let $\iota$ be as in~\eqref{eq:iota}. We have $K'\le\iota(0)<\iota(1)\le K$. So $K\not\le\iota(0)$, and $K'\le\iota(0)\le K_-$ by~\eqref{eq:minus}. This is~\ref{w1}. The element $Z=\iota(0)$ satisfies~\ref{w2}, because the sets of the negative and of the positive rational numbers are order isomorphic to $\mathbb Q$. For~\ref{w3} we choose $x_j\in\iota(2j+1)\setminus\iota(2j)_-$ for $j\ge1$; this is possible by~\eqref{eq:minus}. If $i<j$, then $x_i\in\iota(2i+1)$ and $\iota(2i+1)<\iota(2j)$, so $x_i\in\iota(2j)_-$. Moreover $K'_-\le\iota(2j)_-$. If a linear combination of $x_1,\dots,x_m$ belongs to $K'_-$ and $x_j$ is the last vector with a coefficient different from $0$, then $x_j\in\iota(2j)_-$, a contradiction. So the vectors $x_1,x_2,\dots\in K$ are linearly independent modulo $K'_-$, and $K\not\subseteq K'_-+E$ for all finite-dimensional spaces $E$.

(b) By Lemma~\ref{lem:raney} we can choose successively $c_{1/2},c_{1/4},c_{3/4},c_{1/8},\dots$ in $\LL$ such that $Q'\wb c_t\wb c_{t'}\wb Q$ for all $t<t'$ in the set of the numbers $j2^{-n}$ with integers $n\ge1$ and $0<j<2^n$. This set is order isomorphic to $\mathbb Q$. The elements $c_t$ do not belong to $J$, and hence they are pairwise different.
\end{proof}

For $N\in\LL$ let
\[
N^\circ=\sup\{K'\in\LL:(K',N)\in\cW\},\qquad J(N)=\{p\in J:p\le N,\ p\not\le N^\circ\}.
\]
We call $N^\circ$ the \emph{divisible part} of $N$. By Lemma~\ref{lem:wdiv}\ref{wd1} $N\le\hat N$ implies $N^\circ\le\hat N^\circ$. If $p\in J(N)$, then~\eqref{eq:minus} gives $N^\circ\le p_-$.

\begin{lemma}\label{lem:structure}
If $K,N\in\LL$ and $K\le N$, then $K\le N^\circ\vee\sup\{p\in J(N):p\le K\}$. In particular $N=N^\circ\vee\sup J(N)$.
\end{lemma}

\begin{proof}
Let $K'\wb K$. If no $p\in J$ satisfies $K'\le p\le K$, then $(K',N)\in\cW$ by Lemma~\ref{lem:wdiv}, and $K'\le N^\circ$. Otherwise there is $p\in J$ with $K'\le p\le K$, and $p\le N^\circ$ or $p\in J(N)$. So $K'$ is at most the right side, and the statement follows from Lemma~\ref{lem:raney}.
\end{proof}

For $p\in J$ we have $p^\circ\le p_-$ by~\ref{w1}, so $p\in J(p)$, and Lemma~\ref{lem:structure} for $K=p_*$ and $N=p$ gives
\begin{equation}\label{eq:pstar}
p_*\le p^\circ\vee\sup\{r\in J:r<p\}.
\end{equation}

The following lemma will be used for all our operators.

\begin{lemma}\label{lem:nzero}
Let $T$ be an operator on $X$ with the property in Proposition~\textup{\ref{prop:category}} for the set $\cW$ in~\eqref{eq:iota}. If $M\in\Lat T$ and $x\in M$, then $(N_x)^\circ\subseteq M$.
\end{lemma}

\begin{proof}
Let $N=N_x$ and $(K',N)\in\cW$. By~\ref{w2} there is $Z\in\LL$ with $(K',Z)\in\cW$ and $(Z,N)\in\cW$, and $N\not\le Z_-$ by~\ref{w3}. So $x\notin Z_-$ by~\eqref{eq:nx}, hence $M\not\subseteq Z_-$, and $K'\subseteq M$.
\end{proof}

\section{A biorthogonal system for the completely join-prime elements}\label{sec:functionals}

\subsection{The condition on the lattice}
For $p,q\in J$ let $[p,q]_J=\{r\in J:p\le r\le q\}$. For $p\in J$ let
\[
J_p=\{q\in J:p\le q,\ p\not\le q^\circ,\ [p,q]_J\text{ is finite}\},\qquad Y_p=p_-\vee\sup J_p .
\]
If $q\in J_p$, then $[p,q]_J\subseteq J_p$, since $r\le q$ implies $r^\circ\le q^\circ$. We call a subset $F$ of $J_p$ \emph{initial} if $[p,q]_J\subseteq F$ for all $q\in F$. Every finite subset of $J_p$ is contained in a finite initial subset of $J_p$. For finite sets $F\subseteq J_p$ let
\[
I_F=Y_p\cap\bigcap_{q\in J_p\setminus F}q_-,\qquad V_F=\overline{(Y_p)^\perp+\sum_{q\in J_p\setminus F}(q_-)^\perp},
\]
where the sum consists of all finite sums and the closure is taken in the norm of $X^*$. Clearly $V_F\subseteq(I_F)^\perp$. We shall need the following condition.
\begin{equation}\label{eq:dense}
\begin{gathered}
\text{For every }p\in J\text{ for which }J_p\text{ is infinite there is a finite initial subset }F_1\text{ of }J_p\text{ such}\\
\text{that }V_{F_1}\cap(I_F)^\perp\subseteq V_F\text{ for all finite sets }F\text{ with }F_1\subseteq F\subseteq J_p .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:codim}
The condition~\eqref{eq:dense} is satisfied in each of the following cases.
\begin{enumerate}[label=(\roman*)]
\item\label{gen1} $X$ is quasi-reflexive.
\item\label{gen2} $J$ is a chain, and $K+K'$ is closed for all $K,K'\in\LL$.
\item\label{gen3} The set $J_p$ is finite for all $p\in J$. For example, this is true if $J$ is a chain that contains no sequence $t_1<t_2<\cdots$ such that for every $i$ no element of $J$ lies between $t_i$ and $t_{i+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We also write $V^\perp$ for the annihilator of a subspace $V$ of $X^*$ in $X^{**}$. For finite sets $F\subseteq J_p$ let $B_F=(V_F)^\perp$. This is the intersection of $(Y_p)^{\perp\perp}$ and of the spaces $(q_-)^{\perp\perp}$, $q\in J_p\setminus F$. So $B_F\cap X=I_F$, and $B_F\subseteq B_{F'}$ if $F\subseteq F'$. The image of $B_F$ in $X^{**}/X$ increases with $F$, and its dimension is at most $\dim(X^{**}/X)<\infty$. So there is a finite set $F_1\subseteq J_p$ for which it is the greatest, and we may assume that $F_1$ is initial. Let $F$ be finite with $F_1\subseteq F\subseteq J_p$, let $\varphi\in V_{F_1}\cap(I_F)^\perp$ and $w\in B_F$. The images of $B_F$ and $B_{F_1}$ in $X^{**}/X$ are equal, so there is $w_1\in B_{F_1}$ with $w-w_1\in X$. Since $B_{F_1}\subseteq B_F$, we have $w-w_1\in B_F\cap X=I_F$. Hence $w(\varphi)=w_1(\varphi)+\varphi(w-w_1)=0$. By the theorem of Hahn and Banach $\varphi\in V_F$.

(ii) Suppose that $J_p$ is infinite. Since $J_p$ is a chain and all sets $[p,q]_J$ with $q\in J_p$ are finite, every nonempty subset of $J_p$ has a least element. Let $F\subseteq J_p$ be finite, let $q$ be the least element of $J_p\setminus F$, and let $K=q_-$. Then $I_F=Y_p\cap K$ and $V_F$ contains $(Y_p)^\perp+K^\perp$. Let $\varphi\in(Y_p\cap K)^\perp$. The functional $x+x'\mapsto\varphi(x')$, $x\in Y_p$, $x'\in K$, is well defined on the closed subspace $Y_p+K$ and continuous by the open mapping theorem. Let $\kappa\in X^*$ be an extension. Then $\kappa\in(Y_p)^\perp$ and $\varphi-\kappa\in K^\perp$. So $(I_F)^\perp\subseteq V_F$, and the condition is satisfied with $F_1=\emptyset$.

(iii) In this case the condition is empty. If $J$ is a chain and $J_p$ is infinite, then the elements of $J_p$ form a sequence as in~(iii).
\end{proof}

For example, the case~\ref{gen2} contains all nests, since the sum of two elements of a nest is the larger one.

\subsection{The system}

\begin{theorem}\label{thm:system}
Let $\LL$ be a completely distributive subspace lattice on a separable Banach space $X\ne0$, and suppose that~\eqref{eq:dense} is satisfied. There are a countable set $I$, a map $\alpha\mapsto p(\alpha)$ from $I$ to $J$, and vectors $e_\alpha\in p(\alpha)$ and functionals $g_\alpha\in(p(\alpha)_-)^\perp$, $\alpha\in I$, with the following properties.
\begin{enumerate}[label=(S\arabic*)]
\item\label{s1} $\ip{e_\alpha}{g_\beta}=\delta_{\alpha\beta}$ for all $\alpha,\beta\in I$.
\item\label{s2} For every $p\in J$ the space $p$ is the closed linear span of $p^\circ$ and of all $e_\alpha$ with $p(\alpha)\le p$.
\item\label{s3} If $x\in X$ and $p\in J(N_x)$, then there is $\alpha\in I$ with $p\le p(\alpha)\le N_x$ and $\ip x{g_\alpha}\ne0$.
\end{enumerate}
If $p\in J$ and $\dim(p/p_*)=1$, then there is exactly one $\alpha\in I$ with $p(\alpha)=p$.
\end{theorem}

The set $J$ is countable. To see this, choose for every $p\in J$ a vector $x_p\in p$ and a functional $v_p\in(p_-)^\perp$ with $\ip{x_p}{v_p}=1$. If $p\ne q$ in $J$, then $q\not\le p$ or $p\not\le q$. In the first case $x_p\in p\le q_-$ and $\|x_q-x_p\|\ge\|v_q\|^{-1}$, and in the second case $\|x_p-x_q\|\ge\|v_p\|^{-1}$. If $J$ were uncountable, then the norms of uncountably many of the functionals $v_p$ would have a common bound, in contradiction to the separability of $X$.

For the proof of the theorem we use finite systems. A \emph{system} is a finite set $F$ together with elements $p(\alpha)\in J$, $e_\alpha\in p(\alpha)$ and $g_\alpha\in(p(\alpha)_-)^\perp$ for $\alpha\in F$ such that $\ip{e_\alpha}{g_\beta}=\delta_{\alpha\beta}$ for all $\alpha,\beta\in F$. An \emph{extension} of $F$ is a system $\tilde F\supseteq F$ with the same $p(\alpha)$, $e_\alpha$ and $g_\alpha$ for all $\alpha\in F$. Note that for $q\in J$
\begin{equation}\label{eq:vanish}
g_\beta\text{ vanishes on }q\text{ if }p(\beta)\not\le q ,
\end{equation}
since then $q\le p(\beta)_-$. For $q\in J$, $e\in q$ and $g\in(q_-)^\perp$ let
\[
e^F=e-\sum_{\beta\in F,\,p(\beta)\le q}\ip e{g_\beta}e_\beta\in q,\qquad g^F=g-\sum_{\beta\in F,\,p(\beta)\ge q}\ip{e_\beta}gg_\beta\in(q_-)^\perp .
\]
By~\eqref{eq:vanish} $\ip{e^F}{g_\beta}=0$ for all $\beta\in F$. If $p(\beta)\not\ge q$, then $p(\beta)\le q_-$ and $\ip{e_\beta}g=0$. So $\ip{e_\beta}{g^F}=0$ for all $\beta\in F$.

We call $q\in J$ \emph{full} in $F$ if $q$ is the linear span of $q_*$ and of the vectors $e_\beta$, $\beta\in F$, $p(\beta)=q$. These vectors are linearly independent modulo $q_-$, because the functionals $g_\beta$ with $p(\beta)=q$ vanish on $q_-$. Only finitely many $q\in J$ are full in $F$.

\begin{lemma}\label{lem:extend}
Let $F$ be a system, and suppose that $q\in J$ is not full in $F$. Let $e\in q$, $g\in(q_-)^\perp$ and $\delta>0$. There is an extension $\tilde F=F\cup\{\alpha\}$ of $F$ by one element with $p(\alpha)=q$ such that $e$ has distance less than $\delta$ from the linear span of the $e_\beta$ with $\beta\in\tilde F$, $p(\beta)\le q$, and $g$ has distance less than $\delta$ from the linear span of the $g_\beta$ with $\beta\in\tilde F$, $p(\beta)\ge q$.
\end{lemma}

\begin{proof}
There is $e_0\in q$ that does not belong to the linear span of $q_*$ and of the $e_\beta$ with $p(\beta)=q$. Then $(e_0)^F\notin q_*$, because $e_\beta\in q_*$ if $p(\beta)<q$. Since $q_*=q\cap q_-$, there is $g_0\in(q_-)^\perp$ with $\ip{(e_0)^F}{g_0}\ne0$. We have $\ip{(e_0)^F}{(g_0)^F}=\ip{(e_0)^F}{g_0}$. For small $s,t>0$ let $e'=e+se_0$ and $g'=g+tg_0$. The number $\ip{(e')^F}{(g')^F}$ is a polynomial in $s$ and $t$, and the coefficient of $st$ is not $0$. So we can choose $s$ and $t$ such that this number is not $0$, $\|e'-e\|<\delta$ and $\|g'-g\|<\delta$. Let $p(\alpha)=q$, $g_\alpha=(g')^F$, and let $e_\alpha$ be the multiple of $(e')^F$ with $\ip{e_\alpha}{g_\alpha}=1$. This is an extension of $F$, and $e'$ and $g'$ belong to the two linear spans.
\end{proof}

\begin{lemma}\label{lem:represent}
Let $F$ be a system, $p\in J$, $y\in p$ and $\delta>0$. There is an extension $\tilde F$ of $F$ such that $y$ has distance less than $\delta$ from the linear span of $p^\circ$ and of the $e_\beta$ with $\beta\in\tilde F$, $p(\beta)\le p$.
\end{lemma}

\begin{proof}
Let $y'=y^F$, $K=N_{y'}$ and $\Gamma=\{r\in J(p):r\le K\}$. We have $K\le p$, and $K\le p^\circ\vee\sup\Gamma$ by Lemma~\ref{lem:structure}. Let $\Gamma'$ be the set of all $r\in\Gamma$ that are not full in $F$, and let $K_1=p^\circ\vee\sup\Gamma'$. We show that $y'\in K_1$. Suppose that this is false. Then $K\not\le K_1$. So the finite set of all $r\in\Gamma\setminus\Gamma'$ with $r\not\le K_1$ is not empty. Let $r$ be a maximal element of this set. We have $K_1\le r_-$ by~\eqref{eq:minus}. If $r'\in\Gamma\setminus\Gamma'$ is different from $r$, then $r'\le K_1$ or $r\not\le r'$, and so $r'\le r_-$ in both cases. Hence $K\le r_-\vee r$, and $r_-\vee r$ is the linear span of $r_-$ and of the $e_\beta$ with $p(\beta)=r$, because $r$ is full. The functionals $g_\beta$ with $p(\beta)=r$ vanish on $r_-$ and at $y'$. So $y'\in r_-$ and $r\le K\le r_-$, a contradiction.

Hence there are $w\in p^\circ$, different elements $r_1,\dots,r_k\in\Gamma'$ and $z_i\in r_i$ such that $\|y'-w-z_1-\dots-z_k\|<\frac\delta2$. We apply Lemma~\ref{lem:extend} successively to $r_1,\dots,r_k$ with $e=z_i$, $g=0$ and with $\frac\delta{2k}$ instead of $\delta$. This is possible, since $r_i$ is still not full after the first $i-1$ steps. The result is an extension $\tilde F$ as required, because $r_i\le p$ and $y-y'$ belongs to the linear span of the $e_\beta$ with $\beta\in F$, $p(\beta)\le p$.
\end{proof}

\begin{lemma}\label{lem:approx}
Let $p\in J$, suppose that $J_p$ is infinite, and let $F_1$ be as in~\eqref{eq:dense}. Let $h\in(q_-)^\perp$ for some $q\in J_p\setminus F_1$, let $F$ be a system and $\delta>0$. There is an extension $\tilde F$ of $F$ such that $h$ has distance less than $\delta$ from the linear span of $(Y_p)^\perp$ and of the $g_\beta$ with $\beta\in\tilde F$, $p(\beta)\ge p$.
\end{lemma}

\begin{proof}
Let $P$ be the union of $F_1$ and of the set of all $q\in J_p$ that are full in $F$; this is a finite subset of $J_p$. Let
\[
\varphi=h-\sum_{\beta\in F,\,p(\beta)\in J_p\setminus F_1}\ip{e_\beta}h\,g_\beta .
\]
We show that $\varphi$ vanishes on $I_P$. By Lemma~\ref{lem:raney} it suffices to show that $\varphi$ vanishes on all $K'\in\LL$ with $K'\wb I_P$. Since $I_P\le Y_p$, we have $K'\le p_-$ or $K'\le r_0$ for some $r_0\in J_p$. The functional $\varphi$ is a sum of elements of the spaces $(q'_-)^\perp$ with $q'\in J_p\setminus F_1$. Since $q'\ge p$, it vanishes on $p_-$. Let $K'\le r_0\in J_p$. By Lemma~\ref{lem:structure} $K'\le(r_0)^\circ\vee\sup\{r\in J:r\le K'\}$, and $(r_0)^\circ\le p_-$ by $p\not\le(r_0)^\circ$. If $r\in J$, $r\le K'$ and $p\not\le r$, then $r\le p_-$. So it remains to show that $\varphi$ vanishes on every $r\in J$ with $p\le r\le K'$. We have $[p,r]_J\subseteq[p,r_0]_J\subseteq J_p$. If $s\in J_p\setminus P$, then $K'\le I_P\le s_-$ and hence $s\not\le r$. So $[p,r]_J\subseteq P$. We show by induction that $\varphi$ vanishes on all elements $s$ of the finite set $[p,r]_J$. Suppose that $\varphi$ vanishes on all $s'\in J$ with $p\le s'<s$. By~\eqref{eq:pstar} $s_*\le s^\circ\vee\sup\{s'\in J:s'<s\}$. Since $s^\circ\le p_-$ and $s'\le p_-$ if $p\not\le s'$, $\varphi$ vanishes on $s_*$. If $s\in F_1$, then $q'\not\le s$ for all $q'\in J_p\setminus F_1$, since $F_1$ is initial. So $s\le q'_-$ for these $q'$, and $\varphi$ vanishes on $s$. If $s\notin F_1$, then $s$ is full in $F$, and $\ip{e_\beta}\varphi=0$ for all $\beta\in F$ with $p(\beta)=s$ by~\ref{s1} for $F$. So $\varphi$ vanishes on $s$ in this case, too.

Now~\eqref{eq:dense} shows that $\varphi\in V_{F_1}\cap(I_P)^\perp\subseteq V_P$. So there are different elements $q_1,\dots,q_k$ of $J_p\setminus P$ and $\kappa_i\in((q_i)_-)^\perp$ such that $\varphi-\kappa_1-\dots-\kappa_k$ has distance less than $\frac\delta2$ from $(Y_p)^\perp$. The elements $q_i$ are not full in $F$. We apply Lemma~\ref{lem:extend} successively to $q_1,\dots,q_k$ with $e=0$, $g=\kappa_i$ and with $\frac\delta{2k}$ instead of $\delta$, and we get the required extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:system}]
For $p\in J$ let $D_p$ be a countable dense subset of $p$, and let $\Psi_p$ be a countable subset of $(p_-)^\perp$ such that $p_-$ is the set of the common zeros of the elements of $\Psi_p$. If $J_p$ is infinite, let $F_1(p)$ be a set $F_1$ as in~\eqref{eq:dense}, and let $H_p$ be a countable subset of the union of the spaces $(q_-)^\perp$, $q\in J_p\setminus F_1(p)$, such that the intersection of the spaces $q_-$, $q\in J_p\setminus F_1(p)$, is the set of the common zeros of the elements of $H_p$. These sets exist, because $X$ is separable. We start with the empty system and perform the following countably many tasks one after the other. In each task the given system is replaced by an extension or remains as it is. Here $n$ runs through the positive integers.
\begin{enumerate}[label=(T\arabic*)]
\item\label{t1} For $p\in J$, $y\in D_p$ and $n$: Lemma~\ref{lem:represent} with $\delta=\frac1n$.
\item\label{t2} For $p,b\in J$ with $p\le b$, $\psi\in\Psi_b$ and $n$: if there is $q\in[p,b]_J$ that is not full in the given system, then we apply Lemma~\ref{lem:extend} to $q$, $e=0$, $g=\psi$ and $\delta=\frac1n$. Note that $\psi\in(b_-)^\perp\subseteq(q_-)^\perp$.
\item\label{t3} For $p\in J$ with infinite $J_p$, $h\in H_p$ and $n$: Lemma~\ref{lem:approx} with $\delta=\frac1n$.
\end{enumerate}
Let $I$ be the union of all systems that we obtain. Then~\ref{s1} is true, and~\ref{s2} follows from~\ref{t1}. We prove~\ref{s3}.

Let $x\in X$, $N=N_x$ and $p\in J(N)$, and suppose that $\ip x{g_\alpha}=0$ for all $\alpha\in I$ with $p\le p(\alpha)\le N$. If $p(\alpha)\not\le N$, then $N\le p(\alpha)_-$ and $\ip x{g_\alpha}=0$. So we have
\begin{equation}\label{eq:allzero}
\ip x{g_\alpha}=0\qquad\text{for all }\alpha\in I\text{ with }p(\alpha)\ge p .
\end{equation}
Let $J'=\{q\in J(N):q\ge p\}$.

\emph{The set $[p,b]_J$ is finite for all $b\in J'$.} Otherwise it always contains an element that is not full in the given system. So~\ref{t2} shows that every $\psi\in\Psi_b$ belongs to the closed linear span of the $g_\alpha$ with $p(\alpha)\ge p$. By~\eqref{eq:allzero} $\ip x\psi=0$ for all $\psi\in\Psi_b$. So $x\in b_-$ and $b\le N\le b_-$, a contradiction.

Since $p\not\le N^\circ$, we also have $p\not\le b^\circ$ for $b\in J'$, and so $J'\subseteq J_p$. By Lemma~\ref{lem:structure} $N=N^\circ\vee\sup J(N)$. We have $N^\circ\le p_-$, and $r\le p_-$ for all $r\in J(N)\setminus J'$. Hence $N\le Y_p$.

\emph{The set $J'$ has no maximal element.} Suppose that $q$ is maximal in $J'$. If $r\in J(N)$ and $r\ne q$, then $q\not\le r$, and so $r\le q_-$. Moreover $N^\circ\le q_-$. So $N\le q_-\vee q$. If $q$ is not full in any of our systems, then~\ref{t2} for $p=b=q$ shows that every $\psi\in\Psi_q$ belongs to the closed linear span of the $g_\alpha$ with $p(\alpha)\ge q$. If $q$ is full in one of our systems, say in $F$, then for $\psi\in\Psi_q$ the functional $\psi^F$ vanishes on $q_-$ and at the vectors $e_\beta$ with $p(\beta)=q$, and hence on $q_-\vee q$. So $\ip x{\psi^F}=0$. In both cases~\eqref{eq:allzero} gives $\ip x\psi=0$ for all $\psi\in\Psi_q$. So $x\in q_-$ and $q\le N\le q_-$, a contradiction.

So $J'$ is infinite, and hence $J_p$ is infinite. By~\ref{t3}, \eqref{eq:allzero} and $x\in Y_p$ we have $\ip xh=0$ for all $h\in H_p$. So $x\in q_-$ and $N\le q_-$ for all $q\in J_p\setminus F_1(p)$. But there is $q\in J'\setminus F_1(p)$, and it satisfies $q\le N\le q_-$. This contradiction proves~\ref{s3}.

Let $\dim(p/p_*)=1$. There is at most one $\alpha$ with $p(\alpha)=p$, because the corresponding vectors $e_\alpha$ are linearly independent modulo $p_-$. If there were no such $\alpha$, then~\ref{s2} would give $p\le p^\circ\vee\sup\{r\in J:r<p\}\le p_*$, a contradiction.
\end{proof}

\section{Two operators}\label{sec:two}

Let $\mathcal E$ be one of the spaces in Section~\ref{sec:category}, that is, the space of all nuclear operators on $X$ or, if $X$ is a Hilbert space, the space $\bigcap_{p>0}\cS_p$.

\begin{theorem}\label{thm:two}
Let $\LL$ be a completely distributive subspace lattice on a separable Banach space $X\ne0$ for which~\eqref{eq:dense} is satisfied, for example any such lattice on a separable quasi-reflexive space. There are $T_1,T_2\in\mathcal E$ with $\Lat T_1\cap\Lat T_2=\LL$.
\end{theorem}

\begin{proof}
Let $I$, $p(\alpha)$, $e_\alpha$ and $g_\alpha$ be as in Theorem~\ref{thm:system}. By Lemma~\ref{lem:kk} and Proposition~\ref{prop:category} for the linear span of all $\cW$-operators there is an operator $T_1'\in\mathcal E$ with $\LL\subseteq\Lat T_1'$ that has the property in this proposition. Let
\[
T_1=T_1'+T_1'',\qquad T_1''=\sum_{\alpha\ne\beta,\,p(\beta)\le p(\alpha)}\theta_{\beta\alpha}\,e_\beta\otimes g_\alpha,\qquad T_2=\sum_{\alpha\in I}\lambda_\alpha\,e_\alpha\otimes g_\alpha,
\]
where the numbers $\theta_{\beta\alpha}>0$ and $\lambda_\alpha>0$ are so small that both series converge in $\mathcal E$, the numbers $\lambda_\alpha$ are pairwise different, and $\theta_{\beta\alpha}\ne-\ip{T_1'e_\alpha}{g_\beta}$. If $p(\beta)\le p(\alpha)$ and $N\in\LL$, then $e_\beta\otimes g_\alpha$ maps $N$ into $N$, since $p(\alpha)\le N$ or $N\le p(\alpha)_-$. So $\LL\subseteq\Lat T_1\cap\Lat T_2$.

Let $M\in\Lat T_1\cap\Lat T_2$. By~\ref{s1} $\ip{T_2x}{g_\beta}=\lambda_\beta\ip x{g_\beta}$ for all $x\in X$ and $\beta\in I$. If $T_2x=\lambda_\alpha x$, then $\ip x{g_\beta}=0$ for all $\beta\ne\alpha$, and so $x\in\C e_\alpha$. The projection $e_\alpha\otimes g_\alpha$ commutes with $T_2$. So $\lambda_\alpha$ is not an eigenvalue of the restriction of $T_2$ to the kernel of this projection, and $e_\alpha\otimes g_\alpha$ is the Riesz projection of $T_2$ that belongs to $\lambda_\alpha$. Since $T_2$ is compact, the complement of its spectrum is connected, and hence $M$ is invariant under all operators $e_\alpha\otimes g_\alpha$. Let $\alpha\ne\beta$ and $p(\beta)\le p(\alpha)$. Then $M$ is invariant under
\[
(e_\beta\otimes g_\beta)\,T_1\,(e_\alpha\otimes g_\alpha)=\bigl(\ip{T_1'e_\alpha}{g_\beta}+\theta_{\beta\alpha}\bigr)\,e_\beta\otimes g_\alpha,
\]
and the number on the right side is not $0$. So $M$ is invariant under $e_\beta\otimes g_\alpha$ for all $\alpha,\beta\in I$ with $p(\beta)\le p(\alpha)$. Hence $M$ is invariant under $T_1''$ and under $T_1'$.

Let $x\in M$ and $N=N_x$. By Lemma~\ref{lem:nzero} $N^\circ\subseteq M$. Let $p\in J(N)$. By~\ref{s3} there is $\alpha\in I$ with $p\le p(\alpha)\le N$ and $\ip x{g_\alpha}\ne0$. If $p(\beta)\le p$, then $p(\beta)\le p(\alpha)$ and $e_\beta\in M$, since $(e_\beta\otimes g_\alpha)x\in M$. Moreover $p^\circ\le N^\circ\subseteq M$. So $p\subseteq M$ by~\ref{s2}. By Lemma~\ref{lem:structure} $N\subseteq M$. Hence $M=\sup\{N_x:x\in M\}$ belongs to $\LL$.
\end{proof}

\section{One operator}\label{sec:proofA}

In this section we suppose that $J$ is the union of two disjoint sets $J_0$ and $J_1$ with the following properties: $J_0$ is a chain, $\dim(p/p_*)=1$ for all $p\in J_0$, and no element of $J_0$ is comparable with an element of $J_1$. For Theorem~\ref{thmA} we need only the case that $J_1$ is empty. The general case is used in the proof of Theorem~\ref{thmD}. We also suppose that~\eqref{eq:dense} is satisfied, and we fix $I$, $p(\alpha)$, $e_\alpha$ and $g_\alpha$ as in Theorem~\ref{thm:system}. For $t\in J_0$ there is exactly one $\alpha\in I$ with $p(\alpha)=t$, and we write $e_t$ and $g_t$ for $e_\alpha$ and $g_\alpha$. If $t\in J_0$, $p\in J$ and $p\le t$ or $t\le p$, then $p\in J_0$. So~\ref{s2} and~\ref{s3} give the following statements for $t\in J_0$.
\begin{gather}
t\text{ is the closed linear span of }t^\circ\text{ and of all }e_s\text{ with }s\in J_0,\ s\le t.\label{eq:tspan}\\
\text{If }t\in J(N_x),\text{ then there is }q\in J_0\cap J(N_x)\text{ with }t\le q\text{ and }\ip x{g_q}\ne0.\label{eq:tsep}
\end{gather}

If $s<t$ in $J_0$, then $s\le t_*$, and the operator $e_s\otimes g_t$ is strict, since we can take $K'=t_*$ and $K=t$ in~\eqref{eq:strict}. Let $\cF_0$ be the linear span of all $\cW$-operators and of all operators $e_s\otimes g_t$ with $s<t$ in $J_0$, let $\mathbf r$ be a sequence as in Section~\ref{sec:category}, and let $\cK=\cK(\cF_0,\mathbf r)$, where $\mathcal E$ is one of the spaces in Section~\ref{sec:category}.

\begin{lemma}\label{lem:atoms}
There is a dense $G_\delta$ subset $\mathcal G'$ of $\cK$ such that for all $T\in\mathcal G'$, $M\in\Lat T$, $x\in M$ and all $s<t$ in $J_0\cap J(N_x)$ the following is true: if $(N_x)^\circ\subseteq M$ and $\ip x{g_t}\ne0$, then $e_s\in M$.
\end{lemma}

\begin{proof}
For $s<t$ in $J_0$ and $n\ge1$ let $X'_{s,t,n}$ be the set of all $x\in X$ with $\|x\|\le1$, $|\ip x{g_t}|\ge\frac1n$ and $s,t\in J(N_x)$, and let $\mathcal U'_{s,t,n}$ be the set of all $T\in\cK$ for which there is a finite set $\Pi$ of polynomials without constant term such that
\[
\sup_{x\in X'_{s,t,n}}\min_{f\in\Pi}\dist(f(T)x-e_s,(N_x)^\circ)<\tfrac1n .
\]
This set is open in $\cK$. Let $\mathcal G'$ be the intersection of all these sets. If $T\in\mathcal G'$, $M\in\Lat T$, $x\in M$, $\|x\|\le1$, $s,t\in J(N_x)$, $(N_x)^\circ\subseteq M$ and $\ip x{g_t}\ne0$, then the distance of $e_s$ from $M$ is less than $\frac1n$ for all large $n$, and so $e_s\in M$. It remains to show that $\mathcal U'_{s,t,n}$ is dense in $\cK$.

Let $T_0\in\cF_0^{\mathbf r}$. There are a finite set $F\subseteq J_0$ with $s,t\in F$, numbers $a_{hq}\in\C$ and a finite sum $R$ of $\cW$-operators such that
\[
T_0=\sum_{h<q\text{ in }F}a_{hq}\,e_h\otimes g_q+R .
\]
Let $S=T_0+\sum_{h<q\text{ in }F}\theta_{hq}\,e_h\otimes g_q$ with small numbers $\theta_{hq}\in\C$ such that $\omega_{hq}=a_{hq}+\theta_{hq}\ne0$ for all $h<q$ in $F$. Then $S$ is close to $T_0$, and it is a linear combination of strict operators whose number does not depend on the numbers $\theta_{hq}$. As in the proof of Proposition~\ref{prop:category} we have $S\in\cF_0^{\mathbf r}$ if they are sufficiently small.

Let $x\in X$ and $N=N_x$, and suppose that $s,t\in J(N)$. We determine the operator $\bar S$ that $S$ induces on $N/N^\circ$; let $\bar y$ be the class of $y\in N$ in this space. First, $RN\subseteq N^\circ$: let $u\otimes v$ be a summand of $R$ with $(K',K)\in\cW$, $u\in K'$ and $v\in(K_-)^\perp$. If $v$ does not vanish on $N$, then $N\not\le K_-$, so $K\le N$, $(K',N)\in\cW$ and $u\in K'\subseteq N^\circ$. Let $F'=F\cap J(N)$. Let $h<q$ in $F$. If $q\not\le N$, then $g_q$ vanishes on $N\le q_-$. If $q\le N^\circ$, then $e_h\in q\subseteq N^\circ$. If $q\in F'$ and $h\notin F'$, then $h\le N^\circ$ and $e_h\in N^\circ$. Hence
\[
\bar S\bar x=\sum_{h<q\text{ in }F'}\omega_{hq}\,\ip x{g_q}\,\bar e_h .
\]
The vectors $\bar e_h$, $h\in F'$, are linearly independent, because the functionals $g_q$, $q\in F'$, vanish on $N^\circ\le q_-$. Let $\omega$ be the matrix with the entries $\omega_{hq}$ for $h<q$ in $F'$ and $0$ otherwise, and let $\xi=(\ip x{g_q})_{q\in F'}$. Then $\bar S^j\bar x=\sum_{h\in F'}(\omega^j\xi)_h\bar e_h$ for $j\ge1$ by~\ref{s1}.

Suppose that $\xi_t\ne0$. Let $q$ be the greatest element of $F'$ with $\xi_q\ne0$, and let $q_1>q_2>\dots>q_l$ be the elements of $F'$ that are smaller than $q$. For $1\le j\le l$ the vector $\omega^j\xi$ vanishes at all indices greater than $q_j$, and its entry with the index $q_j$ is not $0$. So these $l$ vectors span the space of all vectors in $\C^{F'}$ that vanish at the indices greater than or equal to $q$. This space contains the vector $\eta$ with the entry $1$ at the index $s$ and $0$ otherwise, because $s<t\le q$. Hence there is a polynomial $f$ without constant term such that $f(\omega)\xi=\eta$, and then $f(\bar S)\bar x=\bar e_s$. For general $f$ we have
\[
\dist(f(S)x-e_s,N^\circ)\le\sum_{h\in F'}\bigl|(f(\omega)\xi)_h-\eta_h\bigr|\,\|e_h\| .
\]
There are only finitely many possibilities for the set $F'$, and for given $F'$ the vectors $\xi$ that belong to elements $x\in X'_{s,t,n}$ are contained in a compact subset of $\{\xi\in\C^{F'}:|\xi_t|\ge\frac1n\}$. So there is a finite set $\Pi$ of polynomials without constant term with $\min_{f\in\Pi}\dist(f(S)x-e_s,(N_x)^\circ)<\frac1{2n}$ for all $x\in X'_{s,t,n}$, and $S\in\mathcal U'_{s,t,n}$.
\end{proof}

\begin{theorem}\label{thm:generic}
For all $T$ in a dense $G_\delta$ subset of $\cK$ the following is true: if $M\in\Lat T$ and $x\in M$, and if $M$ contains all $p\in J_1$ with $p\le N_x$, then $N_x\subseteq M$. In particular, $\Lat T=\LL$ for all these $T$ if $J_1$ is empty.
\end{theorem}

\begin{proof}
Let $T\in\mathcal G\cap\mathcal G'$ with the sets $\mathcal G$ of Proposition~\ref{prop:category} and $\mathcal G'$ of Lemma~\ref{lem:atoms}. Let $M\in\Lat T$ and $x\in M$, let $N=N_x$, and suppose that $M$ contains all $p\in J_1$ with $p\le N$. By Lemma~\ref{lem:nzero} $N^\circ\subseteq M$. If $s\in J_0$, $s\le N$ and $s\notin J(N)$, then $e_s\in s\subseteq N^\circ\subseteq M$.

Suppose first that $J_0\cap J(N)$ has no greatest element, and let $p\in J_0\cap J(N)$. We choose $t\in J_0\cap J(N)$ with $p<t$, and $q$ as in~\eqref{eq:tsep}. By Lemma~\ref{lem:atoms} $e_s\in M$ for all $s\in J_0$ with $s<q$, in particular for all $s\le p$. Since $p^\circ\le N^\circ$, \eqref{eq:tspan} gives $p\subseteq M$. So $M$ contains $N^\circ$ and all elements of $J(N)$, and $N\subseteq M$ by Lemma~\ref{lem:structure}.

Now let $t$ be the greatest element of $J_0\cap J(N)$. Then~\eqref{eq:tsep} gives $\ip x{g_t}\ne0$, and by Lemma~\ref{lem:atoms} $e_s\in M$ for all $s\in J_0$ with $s<t$. Let $P$ be the closed linear span of $N^\circ$, of all $p\in J_1$ with $p\le N$, and of all these $e_s$. Then $P\subseteq M$, and by Lemma~\ref{lem:structure} and~\eqref{eq:tspan} $N=P+\C e_t$. The functional $g_t$ vanishes on $P$, because $N^\circ$, all $p\in J_1$ and all $s\in J_0$ with $s<t$ are contained in $t_-$. So $x=\ip x{g_t}e_t+y$ with $y\in P$. Hence $e_t\in M$ and $N\subseteq M$.

If $J_1$ is empty, then $N_x\subseteq M$ for all $x\in M$, and $M=\sup\{N_x:x\in M\}$ belongs to $\LL$. Together with Lemma~\ref{lem:kk} we get $\Lat T=\LL$.
\end{proof}

If $r_1,r_2,\dots$ are given positive numbers and $J_1$ is empty, then Theorem~\ref{thm:generic} gives operators $T$ with $\Lat T=\LL$ and $\|T^s\|\le r_s$ for all $s\ge1$. By Lemma~\ref{lem:kk} all operators in Theorem~\ref{thm:generic} are compact and quasinilpotent, and by Lemma~\ref{lem:codim} the condition~\eqref{eq:dense} is satisfied if $X$ is quasi-reflexive. So this theorem, with $J_0=J$, contains one direction of Theorem~\ref{thmA} and the last statement of that theorem. Corollary~\ref{corB} also follows from it. The completely join-prime elements of a maximal nest form a chain, the condition~\eqref{eq:dense} is satisfied by Lemma~\ref{lem:codim}\ref{gen2}, and the gaps have dimension $1$: if $p$ is a completely join-prime element of a nest and $\dim(p/p_*)\ge2$, then we can add a subspace between $p_*$ and $p$ to the nest.

\section{Necessary conditions}\label{sec:necessity}

\begin{lemma}\label{lem:necessary}
Let $T$ be a compact operator on a Banach space $X$ for which $\LL=\Lat T$ is completely distributive, and let $J$ be the set of the completely join-prime elements of $\LL$.
\begin{enumerate}[label=(\alph*)]
\item\label{nec1} If $p\in J$, then $\dim(p/p_*)=1$, and there is $\lambda_p\in\C$ with $(T-\lambda_p)p\subseteq p_*$.
\item\label{nec2} If $p,q\in J$ are not comparable, then $\lambda_p\ne\lambda_q$.
\item\label{nec3} If $T$ is quasinilpotent, then $\lambda_p=0$ for all $p\in J$, and $J$ is a chain.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The operator that $T$ induces on $p/p_*$ is compact, and it has no nontrivial closed invariant subspaces, since there are no elements of $\LL$ between $p_*$ and $p$. By the theorem of Aronszajn and Smith \cite{AS54} $\dim(p/p_*)=1$.

(b) Let $e_p\in p\setminus p_*$, $e_q\in q\setminus q_*$ and $a=p_*\vee q_*$. If $p\le a\vee q=p_*\vee q$, then $p\le p_*$ or $p\le q$, which is false. In the same way $q\not\le a\vee p$. So $a\vee p\vee q=a+\C e_p+\C e_q$, and this space has dimension $2$ over $a$. If $\lambda_p=\lambda_q=\lambda$, then $T-\lambda$ maps it into $a$, and all subspaces between $a$ and $a\vee p\vee q$ belong to $\LL$. Three different subspaces $N_1,N_2,N_3$ of dimension $1$ over $a$ among them satisfy $N_1\wedge(N_2\vee N_3)=N_1$ and $(N_1\wedge N_2)\vee(N_1\wedge N_3)=a$, and $\LL$ is not distributive, a contradiction.

(c) The operator induced by $T^n$ on $p/p_*$ is the multiplication by $\lambda_p^n$. So $|\lambda_p|^n\le\|T^n\|$ for all $n$, and $\lambda_p=0$. Now~(b) shows that $J$ is a chain.
\end{proof}

Together with Theorem~\ref{thm:generic} this completes the proof of Theorem~\ref{thmA}.

\begin{lemma}\label{lem:separable}
Let $T$ be a compact operator on a Banach space $X$ for which $\Lat T$ is completely distributive. Then $X$ is separable, and $\Lat T$ has a countable join-dense subset.
\end{lemma}

\begin{proof}
The closure $X_0$ of $TX$ is separable, because $T$ is compact. All closed subspaces of $X$ that contain $X_0$ belong to $\Lat T$, and as in the proof of Lemma~\ref{lem:necessary} we get $\dim(X/X_0)\le1$. So $X$ is separable.

The second statement is true for every completely distributive subspace lattice $\LL$ on a separable Banach space $X$; see also \cite[Section~10]{Tom26c}. Let $\mathcal Q$ be the set of all $(u,v)\in X\times X^*$ for which there is $K\in\LL$ with $u\in K$ and $v\in(K_-)^\perp$. As in the proof of Proposition~\ref{prop:category} there is a countable subset $\{(u_i,v_i):i\ge1\}$ of $\mathcal Q$ such that for $(u,v)\in\mathcal Q$, $y\in X$ and $\varepsilon>0$ there is $i$ with $\|u_i-u\|<\varepsilon$ and $|\ip y{v_i-v}|<\varepsilon$. Let $K_i\in\LL$ with $u_i\in K_i$ and $v_i\in((K_i)_-)^\perp$. We show that every $N\in\LL$ is the supremum $N'$ of all $K_i$ with $K_i\le N$. Suppose that $N\not\le N'$. By Lemma~\ref{lem:raney} there is $K\wb N$ with $K\not\le N'$. Since $N\not\le K_-$, there are $u\in K\setminus N'$, $v\in(K_-)^\perp$ and $y\in N$ with $\ip yv\ne0$. So there is $i$ with $u_i\notin N'$ and $\ip y{v_i}\ne0$. Hence $N\not\le(K_i)_-$, and $K_i\le N$ by~\eqref{eq:minus} and~\eqref{eq:wb}. So $u_i\in K_i\subseteq N'$, a contradiction.
\end{proof}

The operators $u_i\otimes v_i$ in this proof have the following property: $\LL$ is the set of all closed subspaces $M$ of $X$ that are invariant under $u_i\otimes v_i$ for all $i\ge1$. By~\eqref{eq:minus} the elements of $\LL$ are invariant. Conversely, let $M$ be invariant, $x\in M$ and $K\wb N_x$. By~\eqref{eq:nx} there is $v\in(K_-)^\perp$ with $\ip xv\ne0$. For $u\in K$ and $\varepsilon>0$ there is $i$ with $\|u_i-u\|<\varepsilon$ and $\ip x{v_i}\ne0$, and so $u_i\in M$. Hence $K\subseteq M$ for all $K\wb N_x$, and $N_x\subseteq M$ by Lemma~\ref{lem:raney}. For Hilbert spaces this is essentially due to Longstaff \cite{Lon75}.

\section{Compact operators in general}\label{sec:general}

In this section we prove Theorem~\ref{thmD}. Note that an element of a product of complete lattices is completely join-prime if and only if one of its coordinates is completely join-prime and all others are $0$.

\begin{proposition}\label{prop:product}
Let $T$ be a compact operator on a Banach space $X\ne0$ for which $\LL=\Lat T$ is completely distributive. Then $\LL$ is isomorphic to a product as in Theorem~\textup{\ref{thmD}}.
\end{proposition}

\begin{proof}
Let $\sigma_0$ be the countable set of the eigenvalues of $T$ that are different from $0$. For $\lambda\in\sigma_0$ let $E_\lambda$ be the corresponding Riesz projection. It has finite rank, and since the complement of the spectrum of $T$ is connected, every $M\in\LL$ is invariant under the resolvents of $T$ and under $E_\lambda$. In particular, the range $r_\lambda$ and the kernel $k_\lambda$ of $E_\lambda$ belong to $\LL$, and we have $r_\lambda\wedge k_\lambda=0$, $r_\lambda\vee k_\lambda=1$, and $r_\lambda\le k_\mu$ for $\lambda\ne\mu$. Let $k=\inf_{\lambda\in\sigma_0}k_\lambda$. Complete distributivity gives
\[
1=\inf_{\lambda\in\sigma_0}(r_\lambda\vee k_\lambda)=\sup_\varphi\inf_{\lambda\in\sigma_0}\varphi(\lambda),
\]
where $\varphi(\lambda)\in\{r_\lambda,k_\lambda\}$. If $\varphi(\lambda)=r_\lambda$ for two different $\lambda$, then the infimum is $0$; if $\varphi(\lambda)=r_\lambda$ for exactly one $\lambda$, then it is $r_\lambda$; and otherwise it is $k$. So $1=k\vee\sup_\lambda r_\lambda$. Complete distributivity also gives $x\wedge\sup S=\sup_{s\in S}(x\wedge s)$ for $x\in\LL$ and $S\subseteq\LL$. Hence $x=(x\wedge k)\vee\sup_\lambda(x\wedge r_\lambda)$ for all $x\in\LL$. If $y\le k$ and $y_\lambda\le r_\lambda$ for $\lambda\in\sigma_0$ are given and $x=y\vee\sup_\lambda y_\lambda$, then $x\wedge k=y$ and $x\wedge r_\lambda=y_\lambda$, since $r_\lambda\wedge k=0$ and $r_\lambda\wedge r_\mu=0$ for $\lambda\ne\mu$. So $x\mapsto(x\wedge k,(x\wedge r_\lambda)_\lambda)$ is an isomorphism of $\LL$ onto the product of the intervals $[0,k]$ and $[0,r_\lambda]$, $\lambda\in\sigma_0$, which are completely distributive. The interval $[0,r_\lambda]$ is the lattice $\Lat T_\lambda$ for the restriction $T_\lambda$ of $T$ to the finite-dimensional space $r_\lambda$, which has only one eigenvalue. Since this lattice is distributive, the eigenspace of $T_\lambda$ has dimension $1$. So $T_\lambda$ has only one Jordan block, and $[0,r_\lambda]$ is a finite chain. The interval $[0,k]$ is $\Lat T'$ for the restriction $T'$ of $T$ to $k$. This operator is compact and has no eigenvalues except possibly $0$, because $k$ is the intersection of the kernels of the projections $E_\lambda$. So it is quasinilpotent, and the completely join-prime elements of $[0,k]$ form a chain by Lemma~\ref{lem:necessary}\ref{nec3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmD}]
If $\LL=\Lat T$ for a compact operator $T$, then the gaps below the completely join-prime elements of $\LL$ have dimension $1$ by Lemma~\ref{lem:necessary}\ref{nec1}, and $\LL$ is isomorphic to a product as in the theorem by Proposition~\ref{prop:product}.

Conversely, suppose that the gaps have dimension $1$, and let an isomorphism of $\LL$ onto $L_0\times\prod_{n\in A}C_n$ be given. Let $k\in\LL$ correspond to the element of the product with the coordinate $1$ in $L_0$ and all others $0$. For $n\in A$ let $r_n\in\LL$ correspond to the element with the coordinate $1$ in $C_n$ and all others $0$, and let $k_n\in\LL$ correspond to the element with the coordinate $0$ in $C_n$ and all others $1$. So
\begin{equation}\label{eq:rnkn}
r_n\wedge k_n=0,\qquad N=(N\wedge r_n)\vee(N\wedge k_n)\quad(N\in\LL),\qquad\inf_{n\in A}k_n=k .
\end{equation}
The interval $[0,r_n]$ is isomorphic to $C_n$, and its elements different from $0$ are completely join-prime elements of $\LL$. Hence $\dim r_n<\infty$, and $X$ is the direct sum of $r_n$ and $k_n$. Let $E_n$ be the projection onto $r_n$ with the kernel $k_n$. For $N\in\LL$ we have $N=(N\cap r_n)+(N\cap k_n)$ and $E_nN=N\cap r_n$.

Let $J_1$ be the set of all completely join-prime elements of $\LL$ that are contained in one of the spaces $r_n$, and let $J_0$ be the set of the other ones. The elements of $J_0$ are contained in $k$ and correspond to the completely join-prime elements of $L_0$. So $J_0$ is a chain, and since $k\cap r_n=0$, no element of $J_0$ is comparable with an element of $J_1$. By Lemma~\ref{lem:codim} the assumptions of Section~\ref{sec:proofA} are satisfied. Let $T_0\in\cK(\cF_0)$ be one of the operators in Theorem~\ref{thm:generic}. We claim that
\begin{equation}\label{eq:tzerok}
T_0r_n=0\quad(n\in A),\qquad T_0X\subseteq k .
\end{equation}
It suffices to show this for the operators $u\otimes v$ whose linear span is $\cF_0$. Let $(K',K)\in\cW$, and let $\iota$ be as in~\eqref{eq:iota}. If $r_n\not\le K_-$, then $K\le r_n$ by~\eqref{eq:minus} and~\eqref{eq:wb}, and $[0,r_n]$ contains the infinitely many elements $\iota(s)$, which is false. So $r_n\le K_-$, and all functionals in $(K_-)^\perp$ vanish on $r_n$. For $s<t$ in $\mathbb Q$ we have $\iota(s)\wb\iota(t)=(\iota(t)\wedge r_n)\vee(\iota(t)\wedge k_n)$, and so $\iota(s)\le r_n$ or $\iota(s)\le k_n$. The first case is possible only for finitely many $s$. So $K'\le k_n$ for all $n$, and $K'\le k$. Now let $s<t$ in $J_0$. Since $t\not\le r_n$, we have $r_n\le t_-$ by~\eqref{eq:minus}. So $g_t$ vanishes on $r_n$, and $e_s\in s\subseteq k$.

Let $R_n$ be a nilpotent operator on $r_n$ with only one Jordan block such that $\Lat R_n=[0,r_n]$. We put
\[
T=T_0+\sum_{n\in A}\mu_n(1+R_n)E_n,
\]
where the numbers $\mu_n>0$ are pairwise different and so small that the series converges in the space $\mathcal E$ of Section~\ref{sec:category}. By Lemma~\ref{lem:kk} and~\eqref{eq:rnkn} $\LL\subseteq\Lat T$, and $T$ is compact.

By~\eqref{eq:tzerok} the restriction of $T$ to $r_n$ is $\mu_n(1+R_n)$. Let $x\in k_n$ and $Tx=\mu_nx$. For $m\in A$, $m\ne n$, the operator $T$ commutes with $E_m$, because it leaves $r_m$ and $k_m$ invariant. So $TE_mx=\mu_nE_mx$ and $E_mx=0$, since $\mu_m$ is the only eigenvalue of $\mu_m(1+R_m)$. Hence $x\in\bigcap_{m\in A}k_m=k$ and $T_0x=Tx=\mu_nx$. Since $T_0$ is quasinilpotent, $x=0$. So $\mu_n$ is not an eigenvalue of the restriction of $T$ to $k_n$, and $E_n$ is the Riesz projection of $T$ that belongs to $\mu_n$.

Let $M\in\Lat T$. As in the proof of Proposition~\ref{prop:product} $M$ is invariant under $E_n$. So $E_nM=M\cap r_n$ is invariant under $\mu_n(1+R_n)$, and it belongs to $[0,r_n]\subseteq\LL$. For $x\in M$ we have $T_0x=Tx-\sum_n\mu_n(1+R_n)E_nx\in M$, since all terms belong to $M$. So $M$ is also invariant under $T_0$. Let $x\in M$. The space $(M\cap r_n)+k_n$ is an element of $\LL$ that contains $x$. So it contains $N_x$, and $N_x\cap r_n=E_nN_x\subseteq M$ for all $n$. If $p\in J_1$ and $p\le N_x$, then $p\le r_n$ for some $n$, and hence $p\subseteq M$. Now Theorem~\ref{thm:generic} gives $N_x\subseteq M$. So $M=\sup\{N_x:x\in M\}$ belongs to $\LL$, and $\Lat T=\LL$.
\end{proof}

\section{Lattices up to isomorphism}\label{sec:abstract}

\begin{proposition}\label{prop:represent}
Let $L$ be a completely distributive lattice with at least two elements and with a countable join-dense subset. Then $L$ is isomorphic to a commutative subspace lattice $\LL$ on a separable Hilbert space $\HH\ne0$ such that $\dim(p/p_*)=1$ for all completely join-prime elements $p$ of $\LL$.
\end{proposition}

\begin{proof}
Let $D$ be a countable join-dense subset of $L$, and let $Q$ be the set of all numbers $j2^{-n}$ with integers $n\ge1$ and $0<j<2^n$. By Lemma~\ref{lem:raney} we can choose for all $d,d'\in D$ with $d\wb d'$ successively elements $c_{1/2},c_{1/4},c_{3/4},c_{1/8},\dots$ of $L$ such that $d\le c_t\wb c_{t'}\le d'$ for $t<t'$ in $Q$. Let $A$ be the countable set of these families $\mathbf c=(c_t)_{t\in Q}$, and let
\[
\pi_{\mathbf c}(x)=\sup\{t\in Q:c_t\le x\}\in[0,1]\qquad(x\in L).
\]
For $S\subseteq L$ we have $\pi_{\mathbf c}(\inf S)=\inf\pi_{\mathbf c}(S)$ and $\pi_{\mathbf c}(\sup S)=\sup\pi_{\mathbf c}(S)$, where the infimum and the supremum of the empty set in $[0,1]$ are $1$ and $0$. In both cases one inequality is clear, because $\pi_{\mathbf c}$ is increasing. If $t<\pi_{\mathbf c}(s)$ for all $s\in S$, then $c_t\le s$ for all $s\in S$, and $c_t\le\inf S$. This proves the first equation. If $t<t'<\pi_{\mathbf c}(\sup S)$, then $c_t\wb c_{t'}\le\sup S$, so $c_t\le s$ and $t\le\pi_{\mathbf c}(s)$ for some $s\in S$. This proves the second one.

If $x\not\le y$ in $L$, then there is $\mathbf c\in A$ with $\pi_{\mathbf c}(x)=1$ and $\pi_{\mathbf c}(y)=0$. Indeed, by Lemma~\ref{lem:raney} there are $a,b_1,b_2,b_3$ with $a\wb b_1\wb b_2\wb b_3\wb x$ and $a\not\le y$. Since $D$ is join-dense, there are $d,d'\in D$ with $a\le d\le b_1$ and $b_2\le d'\le b_3$: the element $b_1$ is the supremum of all $d\in D$ with $d\le b_1$, and the same is true for $b_3$. So $d\wb d'$, $d\not\le y$ and $d'\le x$, and the family $\mathbf c$ that belongs to $(d,d')$ has the required property.

Let $\NN_s=\{f\in L^2[0,1]:f=0\text{ a.e.\ on }[0,s]\}$ for $0\le s\le1$, let $\HH_0$ be the orthogonal sum of copies of $L^2[0,1]$ with the index set $A$, and let
\[
\Psi(x)=\bigoplus_{\mathbf c\in A}\NN_{1-\pi_{\mathbf c}(x)}\qquad(x\in L).
\]
The properties of the maps $\pi_{\mathbf c}$ show that $\Psi$ is an isomorphism of $L$ onto a set $\LL_0$ of closed subspaces of $\HH_0$ that contains $0$ and $\HH_0$ and is closed under intersections and closed linear spans of arbitrary subsets. The projections onto the spaces $\Psi(x)$ are multiplications by indicator functions. So $\LL_0$ is a commutative subspace lattice.

For $K\in\LL_0$ let $P_K$ be the projection onto $K$, and let $J'$ be the set of the completely join-prime elements of $\LL_0$. For $p\in J'$ let $E_p=P_p-P_{p_*}$. For $K\in\LL_0$ we have $P_KE_p=E_p$ if $p\le K$, and $P_KE_p=P_{K\wedge p}E_p=0$ if $p\not\le K$, since then $K\wedge p\le p_*$. Hence the projections $E_p$, $p\in J'$, are orthogonal to each other: if $p\not\le q$, then $P_qE_p=0$ and $E_qE_p=0$. Let $e_p$ be a unit vector in the range of $E_p$, and let $\HH$ be the set of all $x\in\HH_0$ with $E_px\in\C e_p$ for all $p\in J'$. This is a closed subspace, and the projection onto it is $P=1-\sum_{p\in J'}(E_p-e_p\otimes e_p)$. It commutes with all $P_K$, $K\in\LL_0$. So $\LL=\{K\cap\HH:K\in\LL_0\}$ is a commutative subspace lattice on $\HH$, and $K\mapsto K\cap\HH$ preserves arbitrary suprema and infima. This map is injective: if $K,K'\in\LL_0$ and $K<K'$, then the projection $R=P_{K'}-P_K$ is not $0$, and either $RE_p=E_p$ for some $p\in J'$ and $e_p\in K'\setminus K$, or $RE_p=0$ for all $p\in J'$ and $RP=R\ne0$. So $\LL$ is isomorphic to $L$ and $\HH\ne0$. The completely join-prime elements of $\LL$ are the spaces $p\cap\HH$, $p\in J'$, and $p\cap\HH=(p_*\cap\HH)+\C e_p$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corE}]
Let $L$ be a completely distributive lattice with at least two elements. If $L$ is isomorphic to $\Lat T$ for a compact operator $T$ on a Banach space, then $L$ has a countable join-dense subset by Lemma~\ref{lem:separable}, and it is isomorphic to a product as in Theorem~\ref{thmD} by Proposition~\ref{prop:product}. If $T$ is quasinilpotent, then the completely join-prime elements of $L$ form a chain by Lemma~\ref{lem:necessary}\ref{nec3}. Conversely, let $L$ have a countable join-dense subset, and let $\LL$ be the lattice on a separable Hilbert space in Proposition~\ref{prop:represent}. We apply Theorem~\ref{thmA} or Theorem~\ref{thmD} to $\LL$.
\end{proof}
\section{Infinite-dimensional gaps}\label{sec:infinite}

In this section we prove Theorem~\ref{thmG} and Corollary~\ref{corH}. An operator on a Hilbert space $G\ne0$ is called \emph{transitive} if $0$ and $G$ are its only closed invariant subspaces. We use transitive operators on $\ell^2$ that are constructed with the method of \cite{A5}; the other sections do not depend on them.

\subsection{Blocks}
The next proposition contains everything that we need about these operators.

\begin{proposition}\label{prop:block}
Let $\rho_1,\rho_2,\dots$ be positive numbers. There are a transitive operator $A$ on $\ell^2$, vectors $u,v\in\ell^2\setminus\{0\}$, an infinite set $\mathfrak M$ of positive integers and numbers $1=\omega_0\le\omega_1\le\omega_2\le\cdots$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{bl1} $0<\|A^s\|\le\rho_s$ for all $s\ge1$.
\item\label{bl2} $\|A^{m-s}\|\le\omega_s\|A^m\|$ for $m\in\mathfrak M$ and $0\le s\le m$. For every $s\ge0$ the operators $\|A^m\|^{-1}A^{m-s}$ with $m\in\mathfrak M$, $m\ge s$, converge in the weak operator topology to an operator $W_s$ as $m\to\infty$. The operator $W=W_0$ is injective and has dense range.
\item\label{bl3} If $z\in\ell^2$ and $\gamma_1,\gamma_2,\dots\in\C$ satisfy $\sum_{s\ge1}|\gamma_s|\omega_s<\infty$ and $Wz+\sum_{s\ge1}\gamma_sW_su=0$, then $z=0$ and $\gamma_s=0$ for all $s$.
\item\label{bl4} Let $Y$ be a Hilbert space, let $y_1,y_2,\dots\in Y$ with $\sum_{s\ge1}\|y_s\|\omega_s<\infty$, and let $M$ be a closed subspace of $Y\oplus\ell^2$ that contains $\sum_{s\ge1}\ip{W_sz}v\,y_s+Wz$ for all $z\in\ell^2$. Then $y_1\in M$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use the results and the notation of \cite[Sections~3 and~7]{Tom26}. By \cite[Lemma~7.1]{Tom26} there is a transitive operator $A=\beta A'$ with $0<\beta\le1$ and $\|A^s\|\le\rho_s$ for all $s\ge1$, where $A'$ is constructed as in \cite{A5} under the conditions $(\mathrm S_u)$ and $(\mathrm S_v^*)$ of \cite[Section~7]{Tom26}. Here $u$ and $v$ are vectors of the first block $(K_1,T_1)$ of the construction with $u\notin\ran T_1$ and $v\notin\ran T_1^*$. Transitive operators on $\ell^2$ are injective, so $A^s\ne0$, and~\ref{bl1} is true. Let $m_1<m_2<\cdots$ be the exponents in \cite[Lemma~3.1]{Tom26}. By \cite[Lemma~3.3]{Tom26} the numbers
\[
\kappa_s=\sup\{\|A^{m_n-s}\|/\|A^{m_n}\|:n\ge1,\ m_n\ge s\}\qquad(s\ge0)
\]
are finite, and $\kappa_s\ge\beta^{-s}$ by \cite[Remark~7.4]{Tom26}. By a diagonal argument there is an infinite subset $\mathfrak M$ of $\{m_1,m_2,\dots\}$ such that the limits $W_s$ in~\ref{bl2} exist for all $s$. Then $\|W_s\|\le\kappa_s$, and $W$ is injective and has dense range by \cite[Corollary~3.2]{Tom26}. By \cite[Lemmas~7.3 and~7.6, Remark~7.4]{Tom26} there are vectors $\psi_n^{(t)}$ and $\varphi_n^{(t)}$ for $n\ge2$ and $1\le t<m_n$ with $\|\psi_n^{(t)}\|\le\|\psi_n^{(1)}\|$ and
\begin{gather*}
\|W^*\psi_n^{(t)}\|\le2^{3-n},\qquad \|W\varphi_n^{(t)}\|\le2^{3-n},\\
\bigl|\beta^s\ip{W_su}{\psi_n^{(t)}}-\delta_{st}\bigr|\le2^{2-n},\qquad \bigl|\beta^s\ip{W_s\varphi_n^{(t)}}v-\delta_{st}\bigr|\le2^{2-n}\qquad(1\le s,t\le m_n-2).
\end{gather*}
Let $\mu_s$ be the maximum of $1$ and of the numbers $\|\psi_n^{(1)}\|$ and $\|\varphi_n^{(1)}\|$ with $n\ge2$ and $m_n\le s+1$, and let $\omega_s=\max_{1\le r\le s}\kappa_r\mu_r$ for $s\ge1$. Since $\kappa_r\ge1$, we have $1=\omega_0\le\omega_1\le\cdots$, and~\ref{bl2} is true.

\ref{bl3} Let $t\ge1$. We take the inner product of the equation with $\psi_n^{(t)}$, where $n$ is so large that $t\le m_n-2$. For $s>m_n-2$ we have $m_n\le s+1$, and so $\kappa_s\|\psi_n^{(1)}\|\le\omega_s$. Hence
\[
\beta^{-t}|\gamma_t|\le2^{3-n}\|z\|+2^{2-n}\sum_{s\le m_n-2}|\gamma_s|\beta^{-s}+\|u\|\sum_{s>m_n-2}|\gamma_s|\omega_s .
\]
Since $\beta^{-s}\le\kappa_s\le\omega_s$, the right side tends to $0$ as $n\to\infty$. So $\gamma_t=0$ for all $t$, and $Wz=0$ gives $z=0$.

\ref{bl4} We put $z=\varphi_n^{(1)}$ and let $n\to\infty$. Then $Wz\to0$, and as in the proof of~\ref{bl3} $\sum_s\ip{W_sz}vy_s$ converges to $\beta^{-1}y_1$ in norm. Since $M$ is closed, $y_1\in M$.
\end{proof}

\subsection{The insertion of a gap}

\begin{lemma}\label{lem:insert}
Let $G$ be a Hilbert space, and let $A$, $u$, $v$, $\mathfrak M$ and $\omega_s$ be as in Proposition~\textup{\ref{prop:block}}, with $G$ instead of $\ell^2$. Let $R$ be an operator on a Hilbert space $Y$, and let $g,h\in Y$ be vectors with the following properties.
\begin{enumerate}[label=(\roman*)]
\item\label{ins1} $\ip{R^sg}h=0$ for all $s\ge0$.
\item\label{ins2} $\|R^m\|/\|A^m\|\to0$ as $m\to\infty$ in $\mathfrak M$, and $\sum_{s\ge0}(s+1)\|R^s\|\omega_{2s+2}<\infty$.
\end{enumerate}
Let $T$ be the operator on $Y\oplus G$ with $T(y+z)=\bigl(Ry+\ip zvg\bigr)+\bigl(Az+\ip yhu\bigr)$ for $y\in Y$ and $z\in G$. If $M\in\Lat T$ and $M\not\subseteq Y$, then $G\subseteq M$.
\end{lemma}

\begin{proof}
For $x=y+z$ with $y\in Y$ and $z\in G$ let $T^mx=y_m+z_m$ with $y_m\in Y$ and $z_m\in G$, and let $\gamma_s=\ip{R^{s-1}y}h$ for $s\ge1$. By induction we have for $m\ge0$
\begin{equation}\label{eq:zy}
z_m=A^mz+\sum_{s=1}^m\gamma_sA^{m-s}u,\qquad y_m=R^my+\sum_{t=1}^m\ip{z_{m-t}}v\,R^{t-1}g,
\end{equation}
since the second equation and~\ref{ins1} give $\ip{y_m}h=\ip{R^my}h=\gamma_{m+1}$.

By~\ref{ins2} the numbers $\|R^s\|$ are bounded, and $\omega_{s+t}\le\omega_{2\max(s,t)}$. So
\begin{equation}\label{eq:double}
\sum_{s,t\ge1}\|R^{s-1}\|\,\|R^{t-1}\|\,\omega_{s+t}\le2\sup_{s\ge0}\|R^s\|\sum_{t\ge1}t\,\|R^{t-1}\|\,\omega_{2t}<\infty .
\end{equation}
Let $m\in\mathfrak M$ and $0\le t\le m$. By Proposition~\ref{prop:block}\ref{bl2}
\[
\|z_{m-t}\|\le\|A^m\|\Bigl(\omega_t\|z\|+\sum_{s\ge1}|\gamma_s|\,\omega_{s+t}\|u\|\Bigr).
\]
Here $|\gamma_s|\le\|R^{s-1}\|\|y\|\|h\|$. So we can use dominated convergence in~\eqref{eq:zy}: as $m\to\infty$ in $\mathfrak M$,
\begin{equation}\label{eq:limit}
\frac{z_m}{\|A^m\|}\to Wz+\sum_{s\ge1}\gamma_sW_su\ \text{ weakly},\qquad \frac{y_m}{\|A^m\|}\to\sum_{t\ge1}c_tR^{t-1}g\ \text{ in norm},
\end{equation}
where $c_t=\ip{W_tz+\sum_{s\ge1}\gamma_sW_{s+t}u}v$. If $x$ belongs to some $M\in\Lat T$, then the sum of the two limits also belongs to $M$, because $M$ is weakly closed.

Let $M\in\Lat T$ and $M\not\subseteq Y$. There is $x=y+z\in M$ with $z\ne0$. By Proposition~\ref{prop:block}\ref{bl3} the first limit $z'$ in~\eqref{eq:limit} is not $0$. The second limit belongs to the closed linear span $Y_g$ of the vectors $R^sg$, $s\ge0$. So $M_1=M\cap(Y_g\oplus G)$ contains a vector whose component in $G$ is $z'\ne0$. By~\ref{ins1} $\ip yh=0$ for $y\in Y_g$, and hence
\begin{equation}\label{eq:Yg}
T(y+z)=\bigl(Ry+\ip zvg\bigr)+Az\qquad(y\in Y_g,\ z\in G).
\end{equation}
So $Y_g\oplus G$ and $M_1$ are invariant under $T$, and the set $\Delta$ of the components in $G$ of the vectors in $M_1$ is a linear subspace that is invariant under $A$ and contains $z'$. Since $A$ is transitive, $\Delta$ is dense in $G$. For $y+z\in M_1$ the numbers $\gamma_s=\ip{R^{s-1}y}h$ vanish. So~\eqref{eq:limit} shows that
\[
\sum_{t\ge1}\ip{W_tz}v\,R^{t-1}g+Wz\in M_1\qquad\text{for all }z\in\Delta .
\]
By $\|W_t\|\le\omega_t$ and~\ref{ins2} the left side depends continuously on $z$. So this is true for all $z\in G$. Now Proposition~\ref{prop:block}\ref{bl4} for $y_t=R^{t-1}g$ gives $g\in M_1$. By~\eqref{eq:Yg} $M_1$ contains $R^sg=T^sg$ for all $s\ge0$, and hence $Y_g\subseteq M_1$. So $Wz\in M_1$ for all $z\in G$. The range of $W$ is dense in $G$, and $G\subseteq M_1\subseteq M$.
\end{proof}

\subsection{The decomposition}
In the rest of this section $\LL$ is a completely distributive commutative subspace lattice on a separable Hilbert space $\HH\ne0$, and $J$ is the set of its completely join-prime elements. We suppose that the gaps below the elements of $J$ have dimension $1$ or $\infty$ and that the elements of $J$ whose gap has dimension $1$ form a chain. Let $P_N$ be the projection onto $N\in\LL$. If $p\in J$ and $N\in\LL$, then by~\eqref{eq:minus} and since $p\not\le p_-$
\begin{equation}\label{eq:either}
p\not\le N\iff N\le p_- .
\end{equation}
Since the projections commute and $p_*=p\wedge p_-$, the projection $E_p$ onto the gap $p\ominus p_*$ is equal to $P_p(1-P_{p_-})$. So $P_NE_p=E_p$ if $p\le N$, and $P_NE_p=0$ if $p\not\le N$. Hence $E_pE_q=0$ if $p\ne q$. The set $J$ is countable; see Section~\ref{sec:functionals}.

Let $p_n$, $n\in\mathcal I$, be the different elements of $J$ whose gap has infinite dimension, where $\mathcal I=\{1,2,\dots\}$ or $\mathcal I=\{1,\dots,r\}$ with some $r\ge0$. Let $G_n$ be the gap below $p_n$, let $\HH_c$ be the orthogonal complement of $\bigoplus_{n\in\mathcal I}G_n$ in $\HH$, and let $F$ be the projection onto $\HH_c$. It commutes with all $P_N$. For $N\in\LL$ let $N_c=N\cap\HH_c$; this is the range of $FP_N$. We have
\begin{equation}\label{eq:decomp}
N=N_c\oplus\bigoplus_{n\in\mathcal I,\,p_n\le N}G_n\qquad(N\in\LL).
\end{equation}
Since $F$ commutes with all $P_N$, the map $N\mapsto N_c$ preserves arbitrary suprema and infima. So $\LL_c=\{N_c:N\in\LL\}$ is a commutative subspace lattice on $\HH_c$ if $\HH_c\ne0$, and it is completely distributive. For $K\in\LL_c$ let $K^\sharp$ be the infimum of all $N\in\LL$ with $K\le N_c$. Then $(K^\sharp)_c=K$, and for $N\in\LL$
\begin{equation}\label{eq:sharpc}
K\le N_c\iff K^\sharp\le N .
\end{equation}

\begin{lemma}\label{lem:compress}
\begin{enumerate}[label=(\alph*)]
\item\label{cp1} The completely join-prime elements of $\LL_c$ form a chain, and the gaps below them have dimension $1$.
\item\label{cp2} For $n\in\mathcal I$ there are $g_n\in(p_n)_c$ and $h_n\in\HH_c$ with $h_n\perp((p_n)_-)_c$ such that for all $K\in\LL_c$
\[
g_n\in K\ \Rightarrow\ (p_n)_c\le K,\qquad h_n\perp K\ \Rightarrow\ K\le((p_n)_-)_c .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $q$ be a completely join-prime element of $\LL_c$, and let $p=q^\sharp$. If $p\le\sup S$ with $S\subseteq\LL$, then $q=p_c\le\sup\{s_c:s\in S\}$, so $q\le s_c$ and $p\le s$ for some $s\in S$. So $p\in J$. Since $p_*<p$, we have $q\not\le(p_*)_c$ by~\eqref{eq:sharpc}. So $(p_*)_c\le q_*$, and $q\ominus q_*$ is contained in $p_c\ominus(p_*)_c=F(p\ominus p_*)$. This space is $0$ if the gap below $p$ has infinite dimension. So $p\ominus p_*$ has dimension $1$, and $\dim(q\ominus q_*)=1$. The map $q\mapsto q^\sharp$ is injective, and $q\le q'$ if $q^\sharp\le(q')^\sharp$. So the elements $q$ form a chain.

(b) The projections $P_N$, $N\in\LL$, generate an abelian von Neumann algebra $\mathcal D$ on $\HH$, and $F\in\mathcal D$. Let $V$ be a closed subspace of $\HH$ whose projection belongs to $\mathcal D$. Since $\HH$ is separable, $V$ contains a separating vector for the restriction of $\mathcal D$ to $V$, that is, a vector $\xi$ such that $D\xi=0$ with $D\in\mathcal D$ implies $DV=0$. Let $g_n$ be such a vector for $V=(p_n)_c$, and let $h_n$ be such a vector for $V=\HH_c\ominus((p_n)_-)_c$. If $g_n\in K=N_c$, then $(1-P_N)g_n=0$, so $(p_n)_c\subseteq N\cap\HH_c=K$. If $h_n\perp K=N_c$, then $P_NFh_n=0$, so $P_NFV=0$. Hence $K\perp V$ and $K\le((p_n)_-)_c$.
\end{proof}

The properties in~\ref{cp2} remain valid if the vectors $g_n$ and $h_n$ are multiplied by positive numbers.

\subsection{The construction}
We choose for $n=1,2,\dots$ in $\mathcal I$ one after the other an operator $A_n$ on $G_n$ and numbers $1\ge\zeta_{n,1}\ge\zeta_{n,2}\ge\dots>0$ as follows. By Proposition~\ref{prop:block} there are $A_n$, $u_n,v_n\in G_n$, $\mathfrak M_n$ and $\omega_{n,s}$, $s\ge0$, with the properties there, with $G_n$ instead of $\ell^2$, and with
\begin{equation}\label{eq:choiceA}
\|A_n^s\|\le s^{-s},\qquad \|A_n^s\|\le\zeta_{i,9n^2s}\qquad(s\ge1,\ i<n).
\end{equation}
Then we choose the numbers $\zeta_{n,s}$ such that
\begin{equation}\label{eq:choicez}
\zeta_{n,s}\le8^{-s}\min\bigl\{\|A_n^s\|,\ \omega_{n,2s+2}^{-1}\bigr\}\qquad(s\ge1).
\end{equation}
For $s\ge1$ let $r_s$ be the minimum of $1$ and of the finitely many numbers $\zeta_{i,9s^2}$ with $i\in\mathcal I$ and $i\le s$. By Lemma~\ref{lem:compress}\ref{cp1}, Lemma~\ref{lem:codim} and Theorem~\ref{thm:generic}, applied to $\LL_c$ and to the sequence $\mathbf r=(r_1,r_2,\dots)$, there is a compact quasinilpotent operator $C$ on $\HH_c$ with
\begin{equation}\label{eq:choiceC}
\Lat C=\LL_c,\qquad \|C\|\le1,\qquad \|C^s\|\le\zeta_{i,9s^2}\qquad(s\ge1,\ i\in\mathcal I,\ i\le s);
\end{equation}
if $\HH_c=0$, let $C=0$. We regard $C$ and the operators $A_n$ as operators on $\HH$ that vanish on the orthogonal complement of $\HH_c$ and of $G_n$, respectively. Let $\xi_n$ be the minimum of $1$ and of the numbers $\zeta_{i,9n^2}$ with $i<n$. We multiply the vectors $g_n$ and $h_n$ in Lemma~\ref{lem:compress} by small positive numbers and choose numbers $\varepsilon_{kl}>0$ for all $k,l\in\mathcal I$ with $p_k<p_l$ such that
\begin{equation}\label{eq:choicee}
\|g_n\otimes v_n\|\le4^{-n}\xi_n,\qquad \|u_n\otimes h_n\|\le4^{-n}\xi_n,\qquad \|\varepsilon_{kl}\,u_k\otimes v_l\|\le4^{-k-l}\xi_{\max(k,l)} .
\end{equation}
Let
\begin{equation}\label{eq:Tinf}
T=C+\sum_{n\in\mathcal I}A_n+\sum_{p_k<p_l}\varepsilon_{kl}\,u_k\otimes v_l+\sum_{n\in\mathcal I}\bigl(g_n\otimes v_n+u_n\otimes h_n\bigr).
\end{equation}
The sum of $C$ and of the operators $A_n$ has norm at most $1$, and the sums of the operators of rank one converge absolutely. All summands leave every $N\in\LL$ invariant. For $C$ and $A_n$ this follows from~\eqref{eq:decomp} and~\eqref{eq:choiceC}. If $p_l\le N$, then $u_k\in p_k\subseteq N$ for $p_k<p_l$ and $g_l,u_l\in p_l\subseteq N$. If $p_l\not\le N$, then $v_l\perp N$, since $P_NE_{p_l}=0$, and $N\le(p_l)_-$ by~\eqref{eq:either}. So $N_c\le((p_l)_-)_c$ and $h_l\perp N$. Hence $\LL\subseteq\Lat T$.

\subsection{Estimates}
For $n\in\mathcal I\cup\{0\}$ let $Y_n$ be the orthogonal sum of $\HH_c$ and of all $G_k$ with $k\in\mathcal I$, $k>n$, and let $R_n$ be the compression of $T$ to $Y_n$. So $Y_0=\HH$ and $R_0=T$. For $n\in\mathcal I$ we have $Y_{n-1}=Y_n\oplus G_n$, and $R_{n-1}$ is the operator $T$ in Lemma~\ref{lem:insert} for $R=R_n$, $A=A_n$, $u=u_n$, $v=v_n$ and the vectors
\[
g^{(n)}=g_n+\sum_{k>n,\,p_k<p_n}\varepsilon_{kn}u_k,\qquad h^{(n)}=h_n+\sum_{k>n,\,p_n<p_k}\varepsilon_{nk}v_k
\]
in $Y_n$ instead of $g$ and $h$. Both sums converge by~\eqref{eq:choicee}.

\begin{lemma}\label{lem:words}
Let $n\in\mathcal I$. Then $\ip{R_n^sg^{(n)}}{h^{(n)}}=0$ for all $s\ge0$, and $\|R_n^s\|\le4^s\zeta_{n,s}$ for all $s\ge9n^2$.
\end{lemma}

\begin{proof}
Let $p=p_n$. The projection onto $Y_n$ commutes with all $P_N$. So $N\cap Y_n$ is invariant under $R_n$ for all $N\in\LL$. Since $F$ vanishes on $G_n$, we have $p_c=(p_*)_c$, and $g^{(n)}\in p_*\cap Y_n$. This space is contained in $p_-$. If $p<p_k$, then $p_k\not\le p_-$ and $v_k\perp p_-$. So $h^{(n)}\perp p_-$, and the first statement follows.

Let $s\ge9n^2$, and let $B$ be the orthogonal sum of $C$ and of the operators $A_k$, $k>n$. Then $R_n$ is the sum of $B$ and of all operators of rank one in~\eqref{eq:Tinf} whose indices are greater than $n$, and $R_n^s$ is the sum of $B^s$ and of all products of $s$ factors, each of which is $B$ or one of these operators of rank one, and not all of which are equal to $B$. By~\eqref{eq:choiceA} and~\eqref{eq:choiceC} $\|B^s\|\le\zeta_{n,s}$, because the numbers $\zeta_{n,1},\zeta_{n,2},\dots$ decrease and $n\le s$.

Let $X\ne0$ be one of the other products. Each operator of rank one maps one of the spaces $\HH_c$, $G_k$ into another one and vanishes on the orthogonal complement of the first one. So we can replace each factor $B$ of $X$ by $C$ or by one of the operators $A_k$, and $X$ describes a path through these spaces. Let $k_1,\dots,k_L$ be the indices of the spaces $G_k$ that are visited, one after the other. We have $L\ge1$. If the path leads directly from $G_l$ to $G_k$, then $p_k<p_l$. If it leads from $G_l$ to $\HH_c$ and then to $G_k$, then $\ip{C^eg_l}{h_k}\ne0$ for some $e\ge0$. Since $C^eg_l\in(p_l)_c=((p_l)_*)_c$, it follows that $((p_l)_*)_c\not\le((p_k)_-)_c$. So $(p_l)_*\not\le(p_k)_-$, and $p_k\le(p_l)_*<p_l$ by~\eqref{eq:either}. Hence $p_{k_1}>p_{k_2}>\dots>p_{k_L}$, and the numbers $k_1,\dots,k_L$ are different. We show that
\begin{equation}\label{eq:word}
\|X\|\le4^{-k_1-\dots-k_L}\,\zeta_{n,s} .
\end{equation}
Each of the spaces $G_{k_j}$ is entered or left by a factor of rank one. So by~\eqref{eq:choicee} the product of the norms of the factors of rank one is at most $4^{-k_1-\dots-k_L}\xi_k$, where $k$ is the greatest of the numbers $k_j$, and all other factors have norm at most $1$. We have $k\ge L$ and $k>n$. If $9L^2\ge s$, then $\xi_k\le\zeta_{n,9k^2}\le\zeta_{n,s}$, and~\eqref{eq:word} is true. Let $9L^2<s$. The path stays in $G_{k_j}$ for some number $e_j\ge0$ of steps, and it visits $\HH_c$ at most $L+1$ times. Since each factor of rank one enters or leaves one of the spaces $G_{k_j}$, there are at most $2L$ of them, and $2L<\frac23\sqrt s\le\frac29s$, because $s\ge9$. So the sum of the numbers $e_j$ is at least $\frac s3$, or the total number of factors $C$ is at least $\frac s3$. In the first case there is $j$ with $e_j\ge s/(9k_j^2)$, because $\sum_{k\ge1}\frac1{9k^2}<\frac13$ and the numbers $k_j$ are different. Then $\|A_{k_j}^{e_j}\|\le\zeta_{n,9k_j^2e_j}\le\zeta_{n,s}$ by~\eqref{eq:choiceA}. In the second case the path contains a factor $C^e$ with
\[
e\ge\frac s{3(L+1)}\ge\frac{\sqrt s}2,
\]
because $L+1<\frac13\sqrt s+1\le\frac23\sqrt s$. Since $s\ge9n^2$, we have $e\ge n$ and $\|C^e\|\le\zeta_{n,9e^2}\le\zeta_{n,s}$ by~\eqref{eq:choiceC}. So~\eqref{eq:word} is true in all cases.

There are three kinds of operators of rank one in~\eqref{eq:Tinf}. If it is known for each factor of $X$ whether it is $B$ or to which kind it belongs, then $L$ is known, and $X$ is determined by $k_1,\dots,k_L$. There are at most $4^s$ possibilities for the kinds of the factors, and the sum of $4^{-k_1-\dots-k_L}$ over all $(k_1,\dots,k_L)$ is at most $3^{-L}\le\frac13$. So
\[
\|R_n^s\|\le\bigl(1+\tfrac13\cdot4^s\bigr)\zeta_{n,s}\le4^s\zeta_{n,s}.\qedhere
\]
\end{proof}

By Lemma~\ref{lem:words} and~\eqref{eq:choicez} we have $\|R_n^s\|\le2^{-s}\min\{\|A_n^s\|,\omega_{n,2s+2}^{-1}\}$ for $n\in\mathcal I$ and $s\ge9n^2$. So $R_n$, $A_n$, $g^{(n)}$ and $h^{(n)}$ satisfy the conditions~\ref{ins1} and~\ref{ins2} of Lemma~\ref{lem:insert}.

\subsection{Proof of Theorem~\ref{thmG} and Corollary~\ref{corH}}

\begin{proof}[Proof of Theorem~\ref{thmG}]
Let $\LL$ satisfy the conditions on the gaps. If $\mathcal I$ is empty, then the statement is contained in Theorem~\ref{thmA}. Otherwise let $T$ be the operator in~\eqref{eq:Tinf}.

\emph{$T$ is quasinilpotent.} We use~\eqref{eq:zy} for $R_0=T$ on $\HH=Y_1\oplus G_1$. Let $\lambda>0$. Since $\|A_1^s\|\le s^{-s}$ and $\|R_1^s\|\le\|A_1^s\|$ for $s\ge9$, the series $\sum_s\lambda^s\|A_1^s\|$ and $\sum_s\lambda^s\|R_1^s\|$ converge. So~\eqref{eq:zy} shows that $\sum_m\lambda^m\|z_m\|$ and then $\sum_m\lambda^m\|y_m\|$ are uniformly bounded for $\|x\|\le1$. Hence the numbers $\lambda^m\|T^m\|$ are bounded, and the spectral radius of $T$ is at most $\lambda^{-1}$ for all $\lambda>0$.

\emph{The form of the invariant subspaces.} Let $M\in\Lat T$, $S=\{n\in\mathcal I:G_n\subseteq M\}$ and $M_n=M\cap Y_n$ for $n\in\mathcal I\cup\{0\}$. We show by induction that $M_n\in\Lat R_n$. This is true for $n=0$. Let $n\in\mathcal I$ and $M_{n-1}\in\Lat R_{n-1}$. If $M_{n-1}\subseteq Y_n$, then $M_n=M_{n-1}$ and $n\notin S$, and $R_nx=R_{n-1}x\in M_{n-1}$ for $x\in M_n$, because $R_{n-1}x\in Y_n$. If $M_{n-1}\not\subseteq Y_n$, then $G_n\subseteq M_{n-1}$ by Lemma~\ref{lem:insert}. So $n\in S$, $M_{n-1}=M_n\oplus G_n$, and for $x\in M_n$ the vector $R_nx$ is the difference of $R_{n-1}x$ and of a vector in $G_n$, so $R_nx\in M_{n-1}\cap Y_n=M_n$. This proves the statement for $n$. Moreover we have seen that $M_{n-1}=M_n$ if $n\notin S$, and $M_{n-1}=M_n\oplus G_n$ if $n\in S$. So if $x\in M$ is orthogonal to $G_n$ for all $n\in S$, then $x\in M_n$ for all $n$, and $x\in\bigcap_nY_n=\HH_c$. Hence
\begin{equation}\label{eq:formM}
M=M_c\oplus\bigoplus_{n\in S}G_n,\qquad M_c=M\cap\HH_c .
\end{equation}

\emph{The invariance.} By~\eqref{eq:formM} the components in $\HH_c$ and in the spaces $G_k$ of the vectors in $M$ belong to $M$, and those in $G_k$ vanish if $k\notin S$. Let $x\in M_c$. Then $Tx=Cx+\sum_n\ip x{h_n}u_n\in M$. So $Cx\in M_c$, and $\ip x{h_n}=0$ for all $n\in\mathcal I\setminus S$. For $n\in S$ we have
\[
Tv_n=A_nv_n+\|v_n\|^2\Bigl(g_n+\sum_{p_k<p_n}\varepsilon_{kn}u_k\Bigr)\in M .
\]
So $g_n\in M_c$, and $k\in S$ for all $k$ with $p_k<p_n$. Hence $M_c\in\Lat C=\LL_c$, and Lemma~\ref{lem:compress}\ref{cp2} gives
\begin{equation}\label{eq:sandwich}
(p_n)_c\le M_c\ \text{ for }n\in S,\qquad M_c\le((p_n)_-)_c\ \text{ for }n\in\mathcal I\setminus S .
\end{equation}

\emph{$M$ belongs to $\LL$.} Let $N=(M_c)^\sharp\vee\sup\{p_n:n\in S\}\in\LL$. Then $N_c=M_c$ by~\eqref{eq:sandwich}. If $n\in S$, then $p_n\le N$. Conversely, let $n\in\mathcal I$ and $p_n\le N$. Since $p_n$ is completely join-prime, $p_n\le p_k$ for some $k\in S$ or $p_n\le(M_c)^\sharp$. In the first case $n\in S$. If $n\notin S$ in the second case, then $(M_c)^\sharp\le(p_n)_-$ by~\eqref{eq:sandwich} and~\eqref{eq:sharpc}, and $p_n\le(p_n)_-$, a contradiction. So $\{n\in\mathcal I:p_n\le N\}=S$, and $M=N$ by~\eqref{eq:decomp} and~\eqref{eq:formM}. Hence $\Lat T=\LL$.

\emph{The condition is necessary.} Let $T$ be quasinilpotent with $\Lat T=\LL$, and let $p\in J$. The operator that $T$ induces on $p/p_*$ has no nontrivial closed invariant subspaces. If this space has a finite dimension, then the operator has an eigenvector, and the dimension is $1$. In the proof of Lemma~\ref{lem:necessary}\ref{nec2} and~\ref{nec3} the compactness of $T$ is used only for the dimension of the gaps. So the elements of $J$ whose gap has dimension $1$ form a chain.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corH}]
Let $\NN=\Lat T$ be a nest. As in the preceding proof the gaps of $\NN$ have dimension $1$ or $\infty$. Let $x\ne0$ in $\HH$, and let $\HH_1$ be the closed linear span of all vectors $X_1\cdots X_kx$ with $k\ge0$ and $X_i\in\{T,T^*\}$. This space is separable, and $\HH_1$ and $\HH_1^\perp$ belong to $\Lat T$. One of them contains the other one, so $\HH_1^\perp=0$, and $\HH$ is separable. Conversely, if $\HH$ is separable and no gap of $\NN$ has a finite dimension greater than $1$, then Theorem~\ref{thmG} can be applied, since nests are commutative and completely distributive.
\end{proof}

The necessity of the conditions in Theorem~\ref{thmG} does not depend on the commutativity of $\LL$. So we get the possible dimensions of the gaps for abstract lattices.

\begin{corollary}\label{cor:gapdims}
Let $L$ be a completely distributive lattice with at least two elements and with a countable join-dense subset, let $J(L)$ be the set of its completely join-prime elements, and let $\delta:J(L)\to\{1,\infty\}$ be a function. There are a quasinilpotent operator $T$ on a separable Hilbert space and an isomorphism $\theta$ of $L$ onto $\Lat T$ with $\dim(\theta(p)\ominus\theta(p)_*)=\delta(p)$ for all $p\in J(L)$ if and only if $\{p\in J(L):\delta(p)=1\}$ is a chain.
\end{corollary}

If $\delta(p)=\infty$ for all $p$, then the existence of a bounded operator $T$ with these properties is contained in \cite[Theorem~A]{Tom26c}, and if $L$ is the lattice of all down-sets of a countable partially ordered set, then the corollary is \cite[Theorem~10.1]{Tom26}.

\begin{proof}
The condition is necessary, as we have just seen. Let it be satisfied, and let $\LL$ be the lattice on a separable Hilbert space $\HH$ in Proposition~\ref{prop:represent}. For $p\in J$ let $e_p$ be a unit vector in the gap below $p$. Let $\HH'$ be the subspace of $\HH\otimes\ell^2$ that is generated by all $x\otimes f_1$ with $x\in\HH$ and all $e_p\otimes f$ with $f\in\ell^2$ and $\delta(p)=\infty$, where $f_1$ is the first unit vector of $\ell^2$ and where $\delta$ is regarded as a function on $J$. The projection onto $\HH'$ commutes with the projections onto the spaces $N\otimes\ell^2$, $N\in\LL$. So the spaces $(N\otimes\ell^2)\cap\HH'$ form a commutative subspace lattice, $N\mapsto(N\otimes\ell^2)\cap\HH'$ is an isomorphism, and the gap below the element that belongs to $p$ has dimension $\delta(p)$. Now we can apply Theorem~\ref{thmG}.
\end{proof}

\section{Spaces that are not quasi-reflexive}\label{sec:nonreflexive}

In this section we prove the following theorem and Theorem~\ref{thmL}.

\begin{theorem}\label{thm:nqr}
Let $X$ be a separable Banach space that is not quasi-reflexive. There is a completely distributive subspace lattice $\LL$ on $X$ with the following properties. The completely join-prime elements of $\LL$ form a chain, and the gaps below them have dimension $1$. If $T_1,\dots,T_k$ are finitely many weakly compact operators on $X$ that leave all elements of $\LL$ invariant, then there is a subspace of dimension $1$ that is invariant under $T_1,\dots,T_k$ and does not belong to $\LL$. In particular $\LL\ne\Lat T_1\cap\dots\cap\Lat T_k$ for all finite sets of weakly compact operators.
\end{theorem}

Together with Theorem~\ref{thm:two} this proves Theorem~\ref{thmQ}, since nuclear operators are weakly compact. The idea is the following. We construct a lattice $\LL$ that is isomorphic to the set of all pairs $(m,s)$ with $m\in\{0,1,2,\dots,\infty\}$, $s\in[0,\infty]$ and $s\le m+1$, with the order of the product. The completely join-prime elements are the pairs $(m,0)$ with $1\le m<\infty$. They correspond to subspaces $G_m$ with $\dim G_m=m$, and we denote the closed linear span of all $G_m$ by $Y$. The element $R_n=(G_n)_-$ corresponds to the pair $(n-1,n)$. So $R_n\cap Y=G_{n-1}$. But $R_n$ contains vectors that are very close to certain vectors $y_\tau\in Y$, $\tau\in\N^n$. If $T$ is weakly compact and leaves all elements of $\LL$ invariant, then weak limits of sequences of vectors $Ty_\tau$ with different $\tau\in\N^n$ belong to $R_n\cap Y=G_{n-1}$. If finitely many such operators $T_1,\dots,T_k$ are given, then these limits belong to spaces of finite dimension, and we use this for all $n$ and find a vector $z\in Y\setminus G_1$ with $T_iz=0$ for all $i$. Then $\C z$ is a common invariant subspace that does not belong to $\LL$.

\subsection{Subspaces and quotient spaces}

\begin{lemma}\label{lem:subspace}
Let $E$ be a closed subspace of a separable Banach space $X$, let $\pi:X\to X/E$ be the quotient map, and let $\LL_1$ and $\LL_2$ be completely distributive subspace lattices on $E$ and on $X/E$ whose completely join-prime elements form chains with gaps of dimension $1$. Then
\[
\LL=\LL_1\cup\{\pi^{-1}(N):N\in\LL_2\}
\]
is a subspace lattice on $X$ with the same properties. Moreover, the following is true.
\begin{enumerate}[label=(\alph*)]
\item\label{glue1} If an operator $T$ on $X$ leaves all elements of $\LL$ invariant, then $E$ is invariant under $T$, the restriction of $T$ to $E$ leaves all elements of $\LL_1$ invariant, and the operator that $T$ induces on $X/E$ leaves all elements of $\LL_2$ invariant.
\item\label{glue2} If $M$ is a closed subspace of $E$ that does not belong to $\LL_1$, then $M\notin\LL$. If $M$ is a closed subspace of $X/E$ that does not belong to $\LL_2$, then $\pi^{-1}(M)\notin\LL$.
\end{enumerate}
\end{lemma}

\begin{proof}
The elements of $\LL_1$ are contained in $E$, and the spaces $\pi^{-1}(N)$ contain $E$. So $\LL$ is a subspace lattice on $X$. If $a\wb b$ in $\LL_1$, then $a\wb b$ in $\LL$. If $a\wb b$ in $\LL_2$, then $b\ne0$ and $\pi^{-1}(a)\wb\pi^{-1}(b)$ in $\LL$: if $S\subseteq\LL$ and $\pi^{-1}(b)\le\sup S$, then $S$ is not contained in $\LL_1$, and the elements of $S$ that belong to $\LL_1$ can be omitted. So $\LL$ is completely distributive by Lemma~\ref{lem:raney}. Its completely join-prime elements are those of $\LL_1$ and the spaces $\pi^{-1}(p)$, where $p$ is a completely join-prime element of $\LL_2$. They form a chain, and the gaps below them have dimension $1$. The statement~\ref{glue1} is clear, since $E=\pi^{-1}(0)\in\LL$. The elements of $\LL$ that are contained in $E$ are the elements of $\LL_1$, and those that contain $E$ are the spaces $\pi^{-1}(N)$ with $N\in\LL_2$. This proves~\ref{glue2}.
\end{proof}

So it is sufficient to prove Theorem~\ref{thm:nqr} for a closed subspace $X'\ne X$ of $X$ instead of $X$. Indeed, let $\LL'$ be a lattice as in this theorem on $X'$, and let $\LL$ be the lattice in Lemma~\ref{lem:subspace} for $E=X'$, $\LL_1=\LL'$ and a maximal nest $\LL_2$ on $X/X'$. If $T_1,\dots,T_k$ are weakly compact operators on $X$ that leave all elements of $\LL$ invariant, then there is a subspace of $X'$ of dimension $1$ that is invariant under $T_1,\dots,T_k$ and does not belong to $\LL'$. By Lemma~\ref{lem:subspace}\ref{glue2} it does not belong to $\LL$.

\subsection{The basis}
Davis and Johnson \cite[Theorem~2]{DJ73} proved that every Banach space that is not quasi-reflexive contains a basic sequence $(z_n)_{n\ge0}$ with $\inf_n\|z_n\|>0$ such that the norms of the sums
\[
\sum_{i=j}^kz_{i(i+1)/2+j}\qquad(0\le j\le k<\infty)
\]
have a common bound. This is true for real and for complex scalars. In particular, the norms $\|z_n\|$ are bounded. We call $(z_{i(i+1)/2+j})_{i\ge j}$ the $j$-th row. The rows are pairwise disjoint, and the $j$-th row contains no vector $z_n$ with $n<j$.

Let $\N=\{1,2,\dots\}$, and let $\mathbb S=\bigcup_{m\ge0}\N^m$ be the set of all finite sequences in $\N$. For $\sigma=(\sigma_1,\dots,\sigma_m)\in\mathbb S$ and $l\in\N$ let $|\sigma|=m$ and $\sigma l=(\sigma_1,\dots,\sigma_m,l)$. We write $\sigma|i=(\sigma_1,\dots,\sigma_i)$, and we use this notation also for infinite sequences $\sigma\in\N^\N$. The sequence of length $0$ is denoted by $\emptyset$, like the empty subset of $\mathbb S$; it will always be clear whether an element or a subset of $\mathbb S$ is meant. Let $1^n=(1,\dots,1)\in\N^n$.

We choose different rows one after the other: one row whose first element we call $u_0$, and for every $\sigma\in\mathbb S$ a row $(u_{\sigma,i})_{i\ge1}$ and a row $(v_{\sigma l})_{l\ge1}$. Here $\sigma l$ is treated after $\sigma$, and if $\sigma\ne\emptyset$, then all elements of the row $(v_{\sigma l})_{l\ge1}$ shall come after $v_\sigma$ in the basic sequence. By the remark after Lemma~\ref{lem:subspace} we may assume that $X$ is the closed linear span of all vectors $u_0$, $u_{\sigma,i}$ and $v_\rho$ with $\sigma,\rho\in\mathbb S$, $i\ge1$ and $\rho\ne\emptyset$. They form a basis of $X$ in the order of the basic sequence, and
\begin{equation}\label{eq:order}
v_\rho\text{ comes before }v_{\rho l}\ (\rho\ne\emptyset),\qquad v_{\sigma l}\text{ comes before }v_{\sigma(l+1)}\qquad(\rho,\sigma\in\mathbb S,\ l\ge1).
\end{equation}

Let $\beta_0,\beta_{\sigma,i},\gamma_\rho\in X^*$ be the coordinate functionals that belong to $u_0,u_{\sigma,i},v_\rho$, and for $M\ge1$ let $P_M$ be the projection of $X$ onto the linear span of the first $M$ basis vectors that is given by the basis. There is a number $C\ge1$ that is an upper bound for the norms of the basis vectors, of the coordinate functionals, of the operators $P_M$, and of all sums $\sum_{i\le l}u_{\sigma,i}$ and $\sum_{j\le l}v_{\sigma j}$. Since the norms of the basis vectors are bounded from below, the coordinates of every $x\in X$ tend to $0$. Let $Y$ be the closed linear span of $u_0$ and of all $u_{\sigma,i}$. So $Y$ is the set of all $x\in X$ with $\gamma_\rho(x)=0$ for all $\rho$.

\subsection{An order on \texorpdfstring{$\mathbb S$}{S}}
For $\rho,\rho'\in\mathbb S$ we write $\rho\prec\rho'$ if $\rho'\ne\rho$ is an extension of $\rho$, or if there is $i$ with $\rho|(i-1)=\rho'|(i-1)$ and $\rho_i>\rho'_i$. This is a total order on $\mathbb S$ with the least element $\emptyset$. Let $[\rho]$ be the set of all extensions of $\rho$, including $\rho$. If $\rho\prec\rho'$ and $\rho'\notin[\rho]$, then $\kappa\prec\rho'$ for all $\kappa\in[\rho]$. Hence $\rho\prec\rho'$ implies that $\rho\prec\rho l\prec\rho'$ for all large $l$.

For $x\in X$ and $\rho\in\mathbb S$ let $c_x(\rho)=\sum_{i=1}^{|\rho|}2^i\gamma_{\rho|i}(x)$; so $c_x(\emptyset)=0$. Since the coordinates of $x$ tend to $0$, we have
\begin{equation}\label{eq:cx}
\lim_{l\to\infty}c_x(\rho l)=c_x(\rho)\quad(\rho\in\mathbb S),\qquad\lim_{i\to\infty}2^{-i}c_x(\lambda|i)=0\quad(\lambda\in\N^\N).
\end{equation}
An \emph{upper set} is a set $U\subseteq\mathbb S$ that contains, with each $\rho$, all $\rho'$ with $\rho\prec\rho'$. Any two upper sets are comparable. For an upper set $U$ let
\[
V_U=\{x\in X:c_x\text{ is constant on }U\} .
\]
This is a closed subspace of $X$. For $U=\emptyset$ and $U=\mathbb S$ we have $V_\emptyset=X$ and $V_{\mathbb S}=Y$, and $\bigcap_iV_{U_i}=V_{\bigcup_iU_i}$ for every family $(U_i)$ of upper sets.

Let $\mathcal D$ be the set of all upper sets $U$ for which $\mathbb S\setminus U$ has no greatest element, with the order $U\le U'\Leftrightarrow U\supseteq U'$. It contains $\mathbb S$ and $\emptyset$, and it is closed under intersections. It also contains the sets $U(\rho)=\{\rho':\rho'=\rho\text{ or }\rho\prec\rho'\}$, $\rho\in\mathbb S$, since $\rho'\prec\rho$ implies that $\rho'\prec\rho'l\prec\rho$ for large $l$. So $\mathcal D$ is a complete chain, and suprema in $\mathcal D$ are intersections. If $U$ is an upper set and $\rho$ is the greatest element of $\mathbb S\setminus U$, then $U\cup\{\rho\}=U(\rho)\in\mathcal D$. In this case $\rho l\in U$ for all $l$, and $V_U=V_{U(\rho)}$ by~\eqref{eq:cx}. So if $U$ is the infimum of a family $(U_i)$ in $\mathcal D$, then
\begin{equation}\label{eq:infu}
\bigcap_iV_{U_i}=V_U .
\end{equation}

Let $U\in\mathcal D$, $U\ne\mathbb S$. Then $U$ does not contain the least element of $\mathbb S$. If $\rho\notin U$, then there is $\rho'\notin U$ with $\rho\prec\rho'$, and so $\rho l\notin U$ for all large $l$. Hence there is a unique $\lambda\in\N^\N$ such that $\lambda|i\notin U$ for all $i\ge0$ and $\lambda_{i+1}$ is the smallest number $l$ with $(\lambda|i)l\notin U$. We call $\lambda$ the \emph{branch} of $U$. We have
\begin{equation}\label{eq:branch}
U=\bigcup_{h\ge0}\,\bigcup_{j<\lambda_{h+1}}[(\lambda|h)j],\qquad
U(\lambda|i)=[\lambda|i]\cup\bigcup_{h<i}\,\bigcup_{j<\lambda_{h+1}}[(\lambda|h)j],\qquad U=\bigcap_{i\ge0}U(\lambda|i) .
\end{equation}
In the first equation the right side is contained in $U$, since $(\lambda|h)j\in U$ for $j<\lambda_{h+1}$. Conversely, let $\rho\in\mathbb S$ be different from all $\lambda|i$, let $h$ be maximal with $\rho|h=\lambda|h$, and let $j=\rho_{h+1}$. If $j<\lambda_{h+1}$, then $\rho\in[(\lambda|h)j]$. If $j>\lambda_{h+1}$, then $\rho\prec\lambda|(h+1)$, and so $\rho\notin U$. The second equation follows from the definition of the order, and the third one follows from the first two. So every $U\in\mathcal D\setminus\{\mathbb S\}$ is the supremum of the elements $U(\lambda|i)$ of $\mathcal D$, and they are smaller than $U$.

The branch of the empty upper set is $(1,1,\dots)$. We have $U(1^n)=[1^n]$, $[1^0]=\mathbb S$ and $\bigcap_n[1^n]=\emptyset$. For a nonempty upper set $U$ let $n(U)$ be the smallest $n\ge0$ with $1^n\in U$, that is, with $[1^n]\subseteq U$. It exists, because otherwise $U\subseteq\bigcap_n[1^n]$. If $U\in\mathcal D$ and $n=n(U)\ge1$, then the branch $\lambda$ of $U$ satisfies
\begin{equation}\label{eq:nu}
\lambda|(n-1)=1^{n-1}\qquad\text{and}\qquad\lambda_n\ge2,
\end{equation}
because $1^{n-1}\notin U$ and $1^n\in U$.

\subsection{The subspaces \texorpdfstring{$X_U$}{XU}}
We choose numbers $\varepsilon_\sigma>0$, $\sigma\in\mathbb S$, with $\varepsilon_\sigma\le2^{-|\sigma|-3}C^{-2}$ and $\lim_{l\to\infty}\varepsilon_{\sigma l}=0$ for all $\sigma$. Let $y_\emptyset=u_0$ and
\begin{equation}\label{eq:ytau}
y_{\sigma l}=y_\sigma+\varepsilon_\sigma\sum_{i=1}^lu_{\sigma,i},\qquad\text{so that}\qquad
\|y_{\sigma l}-y_\sigma\|\le C\varepsilon_\sigma\qquad(\sigma\in\mathbb S,\ l\ge1).
\end{equation}
For $\sigma\in\mathbb S$, $l\ge1$ and $\tau=\sigma l$ let
\[
q_\tau=\varepsilon_\sigma^{-1}(\beta_{\sigma,l}-\beta_{\sigma,l+1})-\varepsilon_\tau^{-1}\beta_{\tau,1}\in X^* .
\]
These functionals have the following property. If $y=\sum_\tau\theta_\tau y_\tau$, where $\tau$ runs through $\mathbb S\setminus\{\emptyset\}$ and only finitely many of the numbers $\theta_\tau$ are different from $0$, then
\begin{equation}\label{eq:theta}
q_\tau(y)=\theta_\tau\quad(\tau\ne\emptyset),\qquad\beta_0(y)=\varepsilon_\emptyset^{-1}\beta_{\emptyset,1}(y) .
\end{equation}
To see this, let $\Theta_\rho=\sum_{\tau\in[\rho]}\theta_\tau$ for $\rho\ne\emptyset$. The coordinate $\beta_{\sigma,i}(y_\tau)$ is $\varepsilon_\sigma$ if $\tau\in[\sigma j]$ for some $j\ge i$, and $0$ otherwise. So $\beta_{\sigma,i}(y)=\varepsilon_\sigma\sum_{j\ge i}\Theta_{\sigma j}$, and $q_{\sigma l}(y)=\Theta_{\sigma l}-\sum_{j\ge1}\Theta_{\sigma lj}=\theta_{\sigma l}$. Moreover $\beta_0(y)=\sum_\tau\theta_\tau=\sum_{j\ge1}\Theta_{(j)}$.

For $n\ge1$ we choose an injective map $\iota_n:\N^n\to\{2,3,\dots\}$, and we put $b_\tau=1^{n-1}\iota_n(\tau)$ for $\tau\in\N^n$. So $|b_\tau|=|\tau|$, and the sequences $b_\tau$, $\tau\ne\emptyset$, are pairwise different. We also choose numbers $\eta_\tau>0$ with $\sum_{\tau\ne\emptyset}\eta_\tau(1+\|q_\tau\|)<\infty$. For a nonempty upper set $U$ let $X_U$ be the closed subspace of all $x\in V_U$ with the following properties.
\begin{enumerate}[label=(X\arabic*)]
\item\label{x1} $\beta_0(x)=\varepsilon_\emptyset^{-1}\beta_{\emptyset,1}(x)$.
\item\label{x2} $\gamma_{b_\tau}(x)=\eta_\tau q_\tau(x)$ for all $\tau\in\mathbb S\setminus\{\emptyset\}$.
\item\label{x3} $\beta_{\sigma,i}(x)=0$ for all $\sigma\in\mathbb S$ with $|\sigma|\ge n(U)$ and all $i\ge1$.
\end{enumerate}

\begin{lemma}\label{lem:xu}
\begin{enumerate}[label=(\alph*)]
\item\label{xua} If $U\subseteq U'$ are nonempty upper sets, then $X_U\cap V_{U'}=X_{U'}$. In particular $X_{U'}\subseteq X_U$. Moreover $X_{\mathbb S}=0$ and $X_U\cap Y=0$.
\item\label{xub} Let $U$ be a nonempty upper set, and let $x\in V_U$ be a finite linear combination of basis vectors. Then $x\in Y+X_U$.
\item\label{xuc} Let $U\in\mathcal D\setminus\{\mathbb S\}$, and let $\lambda$ be the branch of $U$. The union of the spaces $V_{U(\lambda|i)}$, $i\ge1$, is dense in $V_U$. If $U\ne\emptyset$, then the union of the spaces $X_{U(\lambda|i)}$, $i\ge1$, is dense in $X_U$.
\item\label{xud} If $U\in\mathcal D$ is not empty, then $V_U$ is the closure of $Y+X_U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $V_{U'}\subseteq V_U$ and $n(U')\le n(U)$, and so $X_{U'}\subseteq X_U\cap V_{U'}$. Let $x\in X_U\cap V_{U'}$. We have to show that $\beta_{\sigma,i}(x)=0$ for all $i$ if $|\sigma|\ge n(U')$. This is true if $|\sigma|\ge n(U)$. Let $n(U')\le m<n(U)$, and suppose that it is true for all $\sigma$ with $|\sigma|=m+1$. Let $|\sigma|=m$, $l\ge1$ and $\tau=\sigma l$. The sequence $1^m$ and its extension $b_\tau$ of length $m+1$ belong to $U'$. So $c_x(b_\tau)=c_x(1^m)$ and $\gamma_{b_\tau}(x)=0$. Since $\beta_{\tau,1}(x)=0$, \ref{x2} gives $\beta_{\sigma,l}(x)=\beta_{\sigma,l+1}(x)$. This is true for all $l$, and $\beta_{\sigma,l}(x)$ tends to $0$ for $l\to\infty$. So $\beta_{\sigma,l}(x)=0$ for all $l$. By induction $x\in X_{U'}$. If $x\in X_{\mathbb S}$, then $x\in V_{\mathbb S}=Y$, all numbers $\beta_{\sigma,i}(x)$ are $0$, and $\beta_0(x)=0$ by~\ref{x1}; so $x=0$. Finally $X_U\cap Y=X_U\cap V_{\mathbb S}=X_{\mathbb S}=0$.

(b) Let $x'=\sum_\rho\gamma_\rho(x)v_\rho+\sum_{\tau\ne\emptyset}\eta_\tau^{-1}\gamma_{b_\tau}(x)y_\tau$. These sums are finite, $x-x'\in Y$, and $c_{x'}=c_x$ is constant on $U$. By~\eqref{eq:theta} $x'$ satisfies~\ref{x1} and~\ref{x2}. If $|\tau|=m$ and $\gamma_{b_\tau}(x)\ne0$, then $c_x(b_\tau)\ne c_x(1^{m-1})$. So $1^{m-1}\notin U$, since otherwise also $b_\tau\in U$, and $m\le n(U)$. Since $\beta_{\sigma,i}(y_\tau)\ne0$ only for $|\sigma|<|\tau|$, $x'$ satisfies~\ref{x3}. So $x'\in X_U$.

(c) If $U=\emptyset$, then $\lambda|i=1^i$ and $U(\lambda|i)=[1^i]$. Every finite linear combination of basis vectors belongs to $V_{[1^i]}$ for large $i$, and these vectors are dense in $V_\emptyset=X$. In the following let $U\ne\emptyset$.

Let $x\in V_U$, and let $c$ be the value of $c_x$ on $U$. For $M\ge1$ let $x_M=P_Mx$, and let $i=i(M)$ be the greatest number $i$ for which $v_{\lambda|i}$ is one of the first $M$ basis vectors. We only consider numbers $M$ for which $i(M)$ exists. For $M\to\infty$ we have $x_M\to x$ and $i(M)\to\infty$. Let $\mathbb S_M$ consist of $\emptyset$ and of all $\rho$ for which $v_\rho$ is one of the first $M$ basis vectors. By~\eqref{eq:order} $\mathbb S_M$ contains, with each element, all its initial segments. So $c_{x_M}(\rho)=c_x(\rho')$, where $\rho'$ is the longest initial segment of $\rho$ that belongs to $\mathbb S_M$.

If $h<i$ and $j<\lambda_{h+1}$, then $(\lambda|h)j\in\mathbb S_M$, because $v_{(\lambda|h)j}$ comes before $v_{\lambda|(h+1)}$. Since $[(\lambda|h)j]\subseteq U$, we get $c_{x_M}=c$ on $[(\lambda|h)j]$. By~\eqref{eq:order} there is $j_0\ge0$ such that the sequences $(\lambda|i)j$ in $\mathbb S_M$ are those with $j\le j_0$, and $j_0<\lambda_{i+1}$ by the choice of $i$. Let $g=2^{-i-1}(c-c_x(\lambda|i))$. For $j\le j_0$ we have $[(\lambda|i)j]\subseteq U$. So $\gamma_{(\lambda|i)j}(x)=g$, and $\gamma_\rho(x)=0$ for all other $\rho\in[(\lambda|i)j]$. Hence the vector
\begin{equation}\label{eq:xprime}
x'=x_M+2g\,v_{\lambda|i}-g\sum_{j=1}^{j_0}v_{(\lambda|i)j}
\end{equation}
satisfies $c_{x'}=c_x(\lambda|i)+2^{i+1}g=c$ on $[\lambda|i]$, and $c_{x'}=c_{x_M}=c$ on $[(\lambda|h)j]$ for $h<i$ and $j<\lambda_{h+1}$. By~\eqref{eq:branch} $x'\in V_{U(\lambda|i)}$. We have $\|x'-x_M\|\le3C|g|$, and $g\to0$ for $M\to\infty$ by~\eqref{eq:cx}. So $x'\to x$, and this proves the first statement.

Now let $x\in X_U$ and $n=n(U)$; so $n\ge1$. Let $M$ be so large that $i=i(M)>n$ and that $u_0$ and $u_{\emptyset,1}$ are among the first $M$ basis vectors. With $x'$ as in~\eqref{eq:xprime} let
\[
D_\tau=\eta_\tau q_\tau(x_M)-\gamma_{b_\tau}(x')\quad(1\le|\tau|\le n),\qquad x''=x'+\sum_{1\le|\tau|\le n}D_\tau v_{b_\tau} .
\]
Only finitely many of the numbers $D_\tau$ are different from $0$. If $|\tau|\le n$, then $|b_\tau|<i$, and so $\gamma_{b_\tau}(x')=\gamma_{b_\tau}(x_M)$ is $0$ or $\gamma_{b_\tau}(x)$. Together with~\ref{x2} for $x$ we get $|D_\tau|\le\eta_\tau\|q_\tau\|(C+1)\|x\|$. For fixed $\tau$ we have $D_\tau=0$ if $M$ is large. So $\sum_\tau|D_\tau|\to0$ and $x''\to x$ for $M\to\infty$. We show that $x''\in X_{U(\lambda|i)}$ for all large $M$.

We first show that $x''\in V_{U(\lambda|i)}$ for all large $M$. Since $x'$ belongs to this space, it suffices to show that for $1\le|\tau|\le n$ and $D_\tau\ne0$ the set $[b_\tau]$ is disjoint from $U(\lambda|i)$; note that the function $c_{v_{b_\tau}}$ is $0$ outside of $[b_\tau]$. Let $|\tau|=m$; so $b_\tau=1^{m-1}j$ with $j=\iota_m(\tau)\ge2$. If $m<n$, or if $m=n$ and $j>\lambda_n$, then $\lambda|(m-1)=1^{m-1}$ and $\lambda_m<j$ by~\eqref{eq:nu}. In this case $\rho\prec\lambda|i$ for all $\rho\in[b_\tau]$. The other sequences $\tau$ satisfy $m=n$ and $\iota_n(\tau)\le\lambda_n$. There are only finitely many of them, and so $D_\tau=0$ for all of them if $M$ is large.

We have $n(U(\lambda|i))=n$, since $1^n\in U\subseteq U(\lambda|i)$ and $1^{n-1}=\lambda|(n-1)\prec\lambda|i$. The coordinates $\beta_0$ and $\beta_{\sigma,k}$ of $x''$ are those of $x_M$. So $x''$ satisfies~\ref{x1}, and also~\ref{x3} for the set $U(\lambda|i)$. By the choice of the numbers $D_\tau$~\ref{x2} is true for $|\tau|\le n$. If $|\tau|=m>n$, then $1^{m-1}$ and $b_\tau$ belong to $[1^n]\subseteq U(\lambda|i)$. So $\gamma_{b_\tau}(x'')=0$, and $q_\tau(x'')=0$ by~\ref{x3}. Hence $x''\in X_{U(\lambda|i)}$.

(d) The space $V_U$ contains $Y$ and $X_U$. If $U=\mathbb S$, then $V_U=Y$. If $U\ne\mathbb S$ and $x\in V_U$, then the vectors $x'$ in the proof of~(c) are finite linear combinations of basis vectors, they belong to $V_{U(\lambda|i)}\subseteq V_U$ and converge to $x$. By~(b) they belong to $Y+X_U$.
\end{proof}

\subsection{The lattice}
Let $e_1=u_{\emptyset,1},e_2,e_3,\dots$ be linearly independent vectors in $Y$ whose linear span is dense in $Y$. For $0\le m<\infty$ let $G_m$ be the linear span of $e_1,\dots,e_m$. Let
\[
\Lambda=\bigl\{(m,U)\in\{0,1,2,\dots,\infty\}\times\mathcal D:m=\infty\text{ or }[1^{m+1}]\subseteq U\bigr\},
\]
and let $N(m,U)=G_m+X_U$ for $m<\infty$ and $N(\infty,U)=V_U$. The set $\Lambda$ with the order of the product is closed under arbitrary suprema and infima in the product of the two complete chains. To see this, let $(m,U)$ be the supremum or the infimum of a family $(m_i,U_i)$ in $\Lambda$, and let $m<\infty$. In the first case $[1^{m+1}]\subseteq[1^{m_i+1}]\subseteq U_i$ for all $i$, and $U$ is the intersection of the sets $U_i$. In the second case $m=m_k$ for some $k$, and $[1^{m+1}]\subseteq U_k\subseteq U$. So $\Lambda$ is a completely distributive lattice.

\begin{lemma}\label{lem:lattice}
The set $\LL$ of the spaces $N(m,U)$, $(m,U)\in\Lambda$, is a subspace lattice on $X$, and $(m,U)\mapsto N(m,U)$ is an isomorphism of $\Lambda$ onto $\LL$. The completely join-prime elements of $\LL$ are the spaces $G_m=N(m,\mathbb S)$, $1\le m<\infty$. They form a chain, and the gaps below them have dimension $1$.
\end{lemma}

\begin{proof}
We have $N(0,\mathbb S)=0$ and $N(\infty,\emptyset)=X$. The map preserves the order by Lemma~\ref{lem:xu}\ref{xua} and since $G_m+X_U\subseteq V_U$.

\emph{Suprema.} Let $(m,U)$ be the supremum of a family $(m_i,U_i)$ in $\Lambda$, and let $W$ be the closed linear span of the spaces $N(m_i,U_i)$. We have $U=\bigcap_iU_i$, and we must show that $N(m,U)\subseteq W$. If $U\ne\mathbb S$ and $\lambda$ is the branch of $U$, then for every $h$ there is $i$ with $\lambda|h\notin U_i$ and hence $U_i\subseteq U(\lambda|h)$. First let $m<\infty$. Then $G_m\subseteq W$, and $X_{U_i}\subseteq W$ for all $i$. If $U=\mathbb S$, then $X_U=0$. Otherwise $X_{U(\lambda|h)}\subseteq W$ for all $h$ by Lemma~\ref{lem:xu}\ref{xua}, and $X_U\subseteq W$ by Lemma~\ref{lem:xu}\ref{xuc}. Now let $m=\infty$. Then $Y\subseteq W$, and $V_{U_i}\subseteq W$ for all $i$; this is clear if $m_i=\infty$, and otherwise it follows from Lemma~\ref{lem:xu}\ref{xud}. If $U=\mathbb S$, then $V_U=Y$. Otherwise $V_{U(\lambda|h)}\subseteq W$ for all $h$, and $V_U\subseteq W$ by Lemma~\ref{lem:xu}\ref{xuc}.

\emph{Infima.} Let $(m,U)$ be the infimum of a nonempty family $(m_i,U_i)$ in $\Lambda$. We must show that $\bigcap_iN(m_i,U_i)\subseteq N(m,U)$. If $m=\infty$, this follows from~\eqref{eq:infu}. If $m<\infty$, let $m_k=m$. Since $N(m_i,U_i)\subseteq V_{U_i}$ for all $i$ and $G_m\subseteq Y\subseteq V_U$, \eqref{eq:infu} and Lemma~\ref{lem:xu}\ref{xua} give
\[
\bigcap_iN(m_i,U_i)\subseteq(G_m+X_{U_k})\cap V_U=G_m+(X_{U_k}\cap V_U)=G_m+X_U=N(m,U).
\]

\emph{The map is injective.} It suffices to show that $N(m',U')\ne N(m,U)$ if $(m',U')<(m,U)$. If $U'=U$, then $m'<m$, and $N(m',U)\cap Y=G_{m'}+(X_U\cap Y)=G_{m'}$, but $e_{m'+1}\in N(m,U)\cap Y$. Now let $U\subsetneq U'$, and let $\lambda$ be the branch of $U$. By~\eqref{eq:branch} there is $i\ge1$ with $U(\lambda|i)\subsetneq U'$, and $U(\lambda|i)$ is the union of finitely many pairwise disjoint sets $[\rho_1],\dots,[\rho_k]$ with $\rho_h\ne\emptyset$. For $w=\sum_h2^{-|\rho_h|}v_{\rho_h}$ the function $c_w$ is $1$ on $U(\lambda|i)$ and $0$ outside. So $w\in V_U$, but $w\notin V_{U'}$. Suppose that $N(m,U)=N(m',U')$. Then $N(m,U)\subseteq V_{U'}$. If $m=\infty$, this means that $V_U\subseteq V_{U'}$. If $m<\infty$, then $V_{U'}$ contains $X_U$ and $Y$, and Lemma~\ref{lem:xu}\ref{xud} gives $V_U\subseteq V_{U'}$. This is a contradiction in both cases.

So $\LL$ is a subspace lattice that is isomorphic to $\Lambda$. If $U\ne\mathbb S$ has the branch $\lambda$, then $(m,U)$ is the supremum of the smaller elements $(m,U(\lambda|i))$ of $\Lambda$, and $(\infty,\mathbb S)$ is the supremum of the elements $(m,\mathbb S)$ with $m<\infty$. So these elements, and the least element $(0,\mathbb S)$, are not completely join-prime. The elements $(m,\mathbb S)$ with $1\le m<\infty$ are completely join-prime, and $(m-1,\mathbb S)$ is the greatest element that is smaller than $(m,\mathbb S)$.
\end{proof}

\subsection{Weakly compact operators}
Let $T_1,\dots,T_k$ be weakly compact operators on $X$ that leave all elements of $\LL$ invariant. We show that there is $z\in Y\setminus G_1$ with $T_iz=0$ for all $i$. This proves Theorem~\ref{thm:nqr}: the subspace $\C z$ is invariant under $T_1,\dots,T_k$, and it does not belong to $\LL$, because the elements of $\LL$ that are contained in $Y=N(\infty,\mathbb S)$ are the spaces $N(m,\mathbb S)$, that is, $G_0,G_1,G_2,\dots$ and $Y$.

\begin{lemma}\label{lem:null}
Let $1\le i\le k$, $n\ge0$ and $\sigma\in\N^n$, and let $L\subseteq\N$ be an infinite set. If $T_iy_{\sigma l}$ converges weakly to $w\in X$ for $l\to\infty$, $l\in L$, then $w\in G_n$.
\end{lemma}

\begin{proof}
For $\tau\in\N^{n+1}$ let $z_\tau=y_\tau+\eta_\tau v_{b_\tau}$. The function $c_{z_\tau}$ is $0$ outside of $[b_\tau]$, and this set is disjoint from $[1^{n+1}]$. So $z_\tau\in V_{[1^{n+1}]}$. By~\eqref{eq:theta} $z_\tau$ satisfies~\ref{x1} and~\ref{x2}, and it satisfies~\ref{x3} for $U=[1^{n+1}]$, since $n([1^{n+1}])=n+1$. So $z_\tau\in X_{[1^{n+1}]}$. The space $R=N(n,[1^{n+1}])=G_n+X_{[1^{n+1}]}$ belongs to $\LL$, and $R\cap Y=G_n+(X_{[1^{n+1}]}\cap Y)=G_n$ by Lemma~\ref{lem:xu}\ref{xua}. Since $\|z_\tau-y_\tau\|\le C\eta_\tau$ and $\sum_\tau\eta_\tau<\infty$, the vectors $T_iz_{\sigma l}$ with $l\in L$ also converge weakly to $w$. We have $T_iy_{\sigma l}\in Y$ and $T_iz_{\sigma l}\in R$. So $w\in R\cap Y=G_n$.
\end{proof}

By~\eqref{eq:ytau} the vectors $y_\tau$, $\tau\in\mathbb S$, are bounded. Since $T_1,\dots,T_k$ are weakly compact, for every $\sigma\in\mathbb S$ there is an infinite set $L_\sigma\subseteq\N$ such that for all $i$ the vectors $T_iy_{\sigma l}$ converge weakly for $l\to\infty$, $l\in L_\sigma$. Let $a_i(\sigma)$ be the limit. If $\sigma\in\N^n$, then $a_i(\sigma)\in G_n$ by Lemma~\ref{lem:null}, and
\[
a(\sigma)=(a_1(\sigma),\dots,a_k(\sigma))
\]
is an element of the space $(G_n)^k$, which has finite dimension. By~\eqref{eq:ytau} we have $\|T_iy_{\sigma l}-T_iy_\sigma\|\le C\varepsilon_\sigma\|T_i\|$ and hence
\begin{equation}\label{eq:sharp}
\|a_i(\sigma)-T_iy_\sigma\|\le C\varepsilon_\sigma\|T_i\|\qquad(\sigma\in\mathbb S,\ 1\le i\le k).
\end{equation}
Moreover
\begin{equation}\label{eq:aconv}
a(\sigma l)\to a(\sigma)\text{ in }(G_{n+1})^k\text{ for }l\to\infty,\ l\in L_\sigma\qquad(\sigma\in\N^n).
\end{equation}
Indeed, $a_i(\sigma l)-T_iy_{\sigma l}$ converges to $0$ in norm by~\eqref{eq:sharp} and since $\varepsilon_{\sigma l}\to0$, and $T_iy_{\sigma l}$ converges weakly to $a_i(\sigma)$. So $a_i(\sigma l)$ converges weakly to $a_i(\sigma)$, and all these vectors belong to the finite-dimensional space $G_{n+1}$.

For a finite linear combination $c=\sum_\sigma c_\sigma\sigma$ of elements of $\N^n$ with coefficients in $\C$ let
\[
y_c=\sum_\sigma c_\sigma y_\sigma\in Y,\qquad a(c)=\sum_\sigma c_\sigma a(\sigma)\in(G_n)^k,\qquad|c|=\sum_\sigma|c_\sigma|\varepsilon_\sigma .
\]
If $a(c)=0$, then~\eqref{eq:sharp} gives $\|T_iy_c\|\le C|c|\|T_i\|$ for all $i$.

\begin{lemma}\label{lem:z}
Let $c$ be such a combination of elements of $\N^n$ with $a(c)=0$, and let $\delta>0$. There is a combination $c'$ of elements of $\N^{n+1}$ with $a(c')=0$, $|c'|<\delta$ and $\|y_{c'}-y_c\|\le C|c|+\delta$.
\end{lemma}

\begin{proof}
For $l_\sigma\in L_\sigma$ we consider the combination $\sum_\sigma c_\sigma(\sigma l_\sigma)$ of elements of $\N^{n+1}$. By~\eqref{eq:ytau} we have $\|\sum_\sigma c_\sigma y_{\sigma l_\sigma}-y_c\|\le C|c|$. Let all $l_\sigma$ tend to $\infty$. Then $\varepsilon_{\sigma l_\sigma}\to0$, and $\sum_\sigma c_\sigma a(\sigma l_\sigma)$ converges to $a(c)=0$ in $(G_{n+1})^k$ by~\eqref{eq:aconv}. Let $\rho_1,\dots,\rho_m\in\N^{n+1}$ be such that $a(\rho_1),\dots,a(\rho_m)$ is a basis of the linear span of all $a(\rho)$, $\rho\in\N^{n+1}$. Then $\sum_\sigma c_\sigma a(\sigma l_\sigma)=\sum_jt_ja(\rho_j)$ with coefficients $t_j$ that tend to $0$. So $c'=\sum_\sigma c_\sigma(\sigma l_\sigma)-\sum_jt_j\rho_j$ has the required properties if the numbers $l_\sigma$ are sufficiently large.
\end{proof}

We have $a(\emptyset)=0$, because $G_0=0$. So we can start with the combination $c^{(0)}=\emptyset$, for which $y_{c^{(0)}}=u_0$ and $|c^{(0)}|=\varepsilon_\emptyset\le2^{-3}C^{-2}$, and use Lemma~\ref{lem:z} successively with $\delta=2^{-n-4}C^{-2}$ for $n=1,2,\dots$. We get combinations $c^{(n)}$ of elements of $\N^n$ with $a(c^{(n)})=0$, $|c^{(n)}|\le2^{-n-4}C^{-2}$ and
\[
\|y_{c^{(n)}}-y_{c^{(n-1)}}\|\le C|c^{(n-1)}|+2^{-n-4}C^{-2}\qquad(n\ge1).
\]
The sum of the right sides is at most $\frac1C(\frac18+\frac1{16}+\frac1{16})=\frac1{4C}$. So the vectors $y_{c^{(n)}}$ converge to some $z\in Y$ with $\|z-u_0\|\le\frac1{4C}$. We have $\|T_iy_{c^{(n)}}\|\le C|c^{(n)}|\|T_i\|\to0$, and hence $T_iz=0$ for all $i$. Moreover $|\beta_0(z)-1|\le\frac14$, but $\beta_0(e_1)=0$. So $z\notin\C e_1=G_1$, and Theorem~\ref{thm:nqr} is proved.\qed

\subsection{Bounded operators}
We prove Theorem~\ref{thmL}. Argyros and Haydon \cite{AH11} constructed an infinite-dimensional separable Banach space $Z$ such that $Z^*$ is isomorphic to $\ell^1$ and every operator on $Z$ is of the form $\lambda+K$ with a scalar $\lambda$ and a compact operator $K$; the complexification of a real space with these properties has them, too. The space $Z$ is not quasi-reflexive, since $Z^{**}$ is isomorphic to $\ell^\infty$ and hence not separable. Let $\LL_Z$ be a lattice as in Theorem~\ref{thm:nqr} on $Z$. If finitely many operators $\lambda_i+K_i$ on $Z$ with compact operators $K_i$ leave all elements of $\LL_Z$ invariant, then the operators $K_i$ have this property, too. So by Theorem~\ref{thm:nqr} for every finite set of operators on $Z$ that leave all elements of $\LL_Z$ invariant there is a common invariant subspace of dimension $1$ that does not belong to $\LL_Z$.

Let $X$ be as in Theorem~\ref{thmL}, and let $X_1$ be a closed subspace of $X$ that is isomorphic to $\ell^1$. Every separable Banach space is isomorphic to a quotient space of $\ell^1$. So there is a closed subspace $E$ of $X_1$ such that $X_1/E$ is isomorphic to $Z$, and we identify these two spaces. We use Lemma~\ref{lem:subspace} for the subspace $E$ of $X_1$, a maximal nest on $E$ and the lattice $\LL_Z$ on $X_1/E$, and we get a lattice $\LL'$ on $X_1$. If $X_1=X$, let $\LL=\LL'$. Otherwise let $\LL$ be the lattice in Lemma~\ref{lem:subspace} for the subspace $X_1$ of $X$, the lattice $\LL'$ on $X_1$ and a maximal nest on $X/X_1$. The lattice $\LL$ is completely distributive. Let $T_1,\dots,T_k$ be operators on $X$ that leave all elements of $\LL$ invariant. By Lemma~\ref{lem:subspace}\ref{glue1} they leave $X_1$ and $E$ invariant, and the operators that they induce on $X_1/E=Z$ leave all elements of $\LL_Z$ invariant. So there is a subspace $M$ of $Z$ of dimension $1$ that is invariant under these operators and does not belong to $\LL_Z$. The preimage of $M$ in $X_1$ is a closed subspace of $X$ that is invariant under $T_1,\dots,T_k$, and by Lemma~\ref{lem:subspace}\ref{glue2}, applied to $\LL'$ and then to $\LL$, it does not belong to $\LL$. So $\LL\ne\Lat T_1\cap\dots\cap\Lat T_k$, and Theorem~\ref{thmL} is proved. In addition, the completely join-prime elements of $\LL$ form a chain, and the gaps below them have dimension $1$.

\begin{remark}
The lattice $\LL$ in Lemma~\ref{lem:lattice} has a countable join-dense subset by the proof of Lemma~\ref{lem:separable}. So by Corollary~\ref{corE}\ref{corEa} it is isomorphic to $\Lat T$ for a compact quasinilpotent operator $T$ on a Hilbert space. So for completely distributive subspace lattices on Banach spaces the property to be equal to $\Lat T$ for a compact operator $T$ does not depend only on the lattice up to isomorphism, even if all gaps below completely join-prime elements have dimension $1$.
\end{remark}

\section{Examples and questions}\label{sec:ex}

\begin{example}\label{ex:cube}
Let $n\ge1$, and let $\LL$ be the set of the spaces $L^2(F)$ in~\eqref{eq:downsets}. We write $y<z$ if $y_i<z_i$ for all $i$, and $Q_y=\{z\in[0,1]^n:z_i\le y_i\text{ for all }i\}$. All down-sets $F$ are measurable, because the boundary of $F$ is a null set: if $z<z'$ and $z'$ is in the closure of $F$, then $z$ is an interior point of $F$ in $[0,1]^n$, so every line in the direction $(1,\dots,1)$ contains at most one boundary point. Every family of measurable subsets of $[0,1]^n$ has a countable subfamily such that, up to null sets, each set of the family is contained in the union of the subfamily and contains its intersection. So $\LL$ is a commutative subspace lattice. Let $F$ be a down-set and $K=L^2(F)$. If the set $\{z\in F:z>y\}$ has positive measure, then $L^2(Q_y)\wb K$: if $K\le\sup_iL^2(F_i)$ with down-sets $F_i$, then some $F_i$ meets this set, and $Q_y\subseteq F_i$. Almost every $z\in F$ is a point of density of $F$ in the interior of $[0,1]^n$. For such $z$ the set $\{z'\in F:z'>z\}$ has positive measure, and it is the union of the sets $\{z'\in F:z'>y\}$ with $y\in\mathbb Q^n$, $y>z$. So one of these sets has positive measure, and then $z\in Q_y$ and $L^2(Q_y)\wb K$. Hence $K$ is the supremum of the spaces $L^2(Q_y)$ with $y\in\mathbb Q^n\cap[0,1]^n$ and $L^2(Q_y)\wb K$, and $\LL$ is completely distributive by Lemma~\ref{lem:raney}. There are no completely join-prime elements: if $K\ne0$ and $t_0$ is the essential supremum of the first coordinate on $F$, then $K$ is the supremum of the spaces $L^2(\{z\in F:z_1\le t\})$, $t<t_0$, and all of them are different from $K$. So Theorem~\ref{thmA} gives a compact quasinilpotent operator $T$ on $L^2([0,1]^n)$ with $\Lat T=\LL$.
\end{example}

\begin{remark}[Chains]\label{ex:chain}
A chain $L$ with at least two elements is isomorphic to $\Lat T$ for a compact operator $T$ on a Banach space if and only if it is isomorphic to a compact subset of $\R$. Indeed, if $L$ is isomorphic to such a lattice $\Lat T$, then by Lemma~\ref{lem:separable} and Proposition~\ref{prop:represent} it is isomorphic to a nest $\LL$ on a separable Hilbert space. Let $P_N$ be the projection onto $N\in\LL$, and let $\{x_k:k\ge1\}$ be a dense subset of the unit ball. Then $N\mapsto\sum_k2^{-k}\|P_Nx_k\|^2$ is an isomorphism of $\LL$ onto a compact subset of $\R$. Conversely, let $L\subseteq\R$ be compact. A countable dense subset of $L$ together with all $b\in L$ for which there is $a<b$ in $L$ such that $L$ has no elements between $a$ and $b$ is a countable join-dense subset of $L$, and we can apply Corollary~\ref{corE}\ref{corEa}.
\end{remark}

\begin{remark}[Down-sets of partially ordered sets]\label{ex:down}
Let $P$ be a nonempty countable partially ordered set, and let $\cO(P)$ be the lattice of all subsets of $P$ that contain, with each element $p$, all $p'\le p$. It is completely distributive, and its completely join-prime elements are the sets $\{p':p'\le p\}$, $p\in P$. So $\cO(P)$ is isomorphic to $\Lat T$ for a compact quasinilpotent operator $T$ if and only if $P$ is a chain. By Corollary~\ref{corE}\ref{corEb} it is isomorphic to $\Lat T$ for a compact operator $T$ if and only if $P$ is the disjoint union of a chain, which may be empty, and of countably many finite chains such that elements of different chains are not comparable. For finite $P$ this is contained in the description of the finite lattices of invariant subspaces of matrices \cite{BF67}.
\end{remark}

\begin{remark}[Products]\label{ex:prod}
Let $L=\prod_{n\in A}L_n$ with a nonempty countable set $A$ and completely distributive lattices $L_n$ that have at least two elements and countable join-dense subsets and whose completely join-prime elements form a chain. An element of $L$ is completely join-prime if and only if one of its coordinates is completely join-prime and all others are $0$. So $L$ is isomorphic to $\Lat T$ for a compact quasinilpotent operator $T$ if and only if at most one of the lattices $L_n$ has completely join-prime elements. For example, a countable product of compact subsets of $\R$, each with at least two elements, has this property if and only if all of them except possibly one are intervals. For special products of intervals such operators are known: direct sums of suitable multiples and powers of the Volterra operator; see \cite{OS83,Mal98}.
\end{remark}

\begin{remark}[Spaces with few operators]\label{ex:few}
Let $Z$ be the space of Argyros and Haydon in Section~\ref{sec:nonreflexive}, on which every operator is of the form $\lambda+K$ with a scalar $\lambda$ and a compact operator $K$. Since $\Lat(\lambda+K)=\Lat K$, our results apply to all operators on $Z$. For example, by Corollary~\ref{corB} a nest of closed subspaces of $Z$ is equal to $\Lat T$ for an operator $T$ on $Z$ if and only if it is maximal. The space $Z$ is separable, and so there is a closed subspace $N$ of $\ell^1$ such that $\ell^1/N$ is isomorphic to $Z$. The space $N$ has infinite dimension, since otherwise $\ell^1/N$ would be isomorphic to $\ell^1$, and not all operators on $\ell^1$ are of the form $\lambda+K$. So both gaps of the nest $\{0,N,\ell^1\}$ have infinite dimension, but this nest is not equal to $\Lat T$ for an operator $T$ on $\ell^1$: such an operator would induce on $\ell^1/N$ an operator $\lambda+K$ without nontrivial closed invariant subspaces, in contradiction to the theorem of Aronszajn and Smith. So Corollary~\ref{corH} is false for $\ell^1$ instead of $\HH$.
\end{remark}

The lattice $\Lat T$ of a compact operator $T$ need not be distributive. Examples are the operators whose kernel has dimension at least $2$ and the operator $V\oplus V$, where $V$ is the Volterra operator. We now show that there are also distributive lattices $\Lat T$ to which our results do not apply.

\begin{proposition}\label{prop:distributive}
There is a compact operator $T$ on a Hilbert space such that $\Lat T$ is distributive, but not completely distributive. Moreover, $T$ can be chosen quasinilpotent.
\end{proposition}

\begin{proof}
For $k\ge1$ let $D_k$ be an operator on a Hilbert space $\HH_k\ne0$, and let $D=\bigoplus_kD_k$ on $\HH=\bigoplus_k\HH_k$. We suppose that $D$ is compact, that $\sum_k\|D_k\|^2<\infty$, that every $K\in\Lat D$ is of the form $K=\bigoplus_kK_k$ with $K_k\in\Lat D_k$, that $\Lat D_k$ is a chain, and that $D_kK$ is dense in $K$ for every $K\in\Lat D_k$. There are two examples. First, let $\HH_k=\C$ and $D_k=2^{-k}$; every $K\in\Lat D$ contains, with each vector, its components, since these are its images under Riesz projections of $D$. Second, let $\HH_k=L^2[0,1]$, and let $\LL$ be the lattice of all spaces $\bigoplus_k\NN_{s_k}$ with $s_k\in[0,1]$, where $\NN_s=\{f:f=0\text{ a.e.\ on }[0,s]\}$. This is a commutative subspace lattice, and it is isomorphic to a product of chains $[0,1]$. So it is completely distributive and has no completely join-prime elements. By Theorem~\ref{thmA} there is a quasinilpotent Hilbert--Schmidt operator $D$ with $\Lat D=\LL$. Since $\HH_k\in\LL$, it is a direct sum of operators $D_k$ with $\Lat D_k=\{\NN_s:0\le s\le1\}$. The closure of $D_k\NN_s$ is some $\NN_{s'}$ with $s'\ge s$, and $s'=s$, since otherwise all closed subspaces between $\NN_{s'}$ and $\NN_s$ belong to $\Lat D_k$. In this case $D$ is quasinilpotent.

Let $g_k\in\HH_k$ with $\|g_k\|=1$, and let $w=(D_k^*g_k)_k\in\HH$. We define $T$ on $\C\oplus\HH$ by
\[
T(\xi,f)=(\ip fw,Df).
\]
This operator is compact, and it is quasinilpotent if $D$ is quasinilpotent. For $K=\bigoplus_kK_k\in\Lat D$ let $\nu_k(K)$ be the norm of the functional $f\mapsto\ip f{g_k}$ on $K_k$. If $\sum_k\nu_k(K)^2<\infty$, let
\[
\Gamma_K=\bigl\{(\textstyle\sum_k\ip{f_k}{g_k},f):f=(f_k)\in K\bigr\} .
\]
We show that $\Lat T$ consists of the spaces $\C\oplus K$, $K\in\Lat D$, and of the spaces $\Gamma_K$, where $K\in\Lat D$ and $\sum_k\nu_k(K)^2<\infty$. These spaces are closed and invariant, since $\sum_k\ip{D_kf_k}{g_k}=\ip fw$. Let $N\in\Lat T$. The space $N+(\C\oplus0)$ is closed and invariant and contains $\C\oplus0$. So it is $\C\oplus K$ with $K\in\Lat D$. If $\C\oplus0\subseteq N$, then $N=\C\oplus K$. Otherwise $N$ is the graph $\{(\varphi(f),f):f\in K\}$ of a bounded linear functional $\varphi$ on $K$, and the invariance means that $\varphi(Df)=\ip fw$ for $f\in K$. For $f\in K_k$ this gives $\varphi(D_kf)=\ip{D_kf}{g_k}$. Since $D_kK_k$ is dense in $K_k$, we have $\varphi(f)=\ip f{g_k}$ for $f\in K_k$. Hence $\sum_k\nu_k(K)^2=\|\varphi\|^2<\infty$ and $N=\Gamma_K$.

Let $\mathcal R$ be the set of all $(K,i)\in\Lat D\times\{0,1\}$ such that $i=1$ if $\sum_k\nu_k(K)^2=\infty$. We have $\C\oplus K\not\subseteq\Gamma_{K'}$ for all $K,K'$, and each of the inclusions $\C\oplus K\subseteq\C\oplus K'$, $\Gamma_K\subseteq\C\oplus K'$ and $\Gamma_K\subseteq\Gamma_{K'}$ is true if and only if $K\subseteq K'$. So $\Lat T$ is isomorphic to $\mathcal R$ with the order of the product. Since the lattices $\Lat D_k$ are chains, for $K,K'\in\Lat D$ and every $k$ the $k$-th components of $K\cap K'$ and $K\vee K'$ are the smaller and the greater one of the $k$-th components of $K$ and $K'$. Therefore
\[
\nu_k(K\cap K')^2+\nu_k(K\vee K')^2=\nu_k(K)^2+\nu_k(K')^2 ,
\]
and $\mathcal R$ is closed under the infimum and the supremum of two elements of $\Lat D\times\{0,1\}$. So $\Lat T$ is distributive.

For $n\ge1$ let $K^{(n)}=\HH_1\oplus\dots\oplus\HH_n$. The closed linear span of the spaces $\Gamma_{K^{(n)}}$ is $\C\oplus\HH$, because its projection to $\HH$ is dense and $\sum_k\nu_k(\HH)^2=\sum_k\|g_k\|^2=\infty$. It contains $\C\oplus0$, but $(\C\oplus0)\cap\Gamma_{K^{(n)}}=0$ for all $n$. So the equation $x\wedge\sup S=\sup_{s\in S}(x\wedge s)$, which holds in every completely distributive lattice, is false in $\Lat T$.
\end{proof}

\begin{question}
Which distributive lattices are isomorphic to $\Lat T$ for a compact operator $T$?
\end{question}

\begin{question}
Let $X$ be a separable Banach space that is not quasi-reflexive. Which completely distributive subspace lattices on $X$ are equal to $\Lat T_1\cap\dots\cap\Lat T_k$ for finitely many compact operators $T_1,\dots,T_k$, and which ones for one compact operator?
\end{question}

\begin{question}
Which completely distributive subspace lattices on a separable Hilbert space are equal to $\Lat T$ for a bounded operator $T$? Theorem~\ref{thmG} gives the answer for commutative lattices and quasinilpotent operators.
\end{question}

\begin{question}
Let $1<p<\infty$ and $p\ne2$. Is every nest on $\ell^p$ whose gaps have dimension $1$ or infinite dimension equal to $\Lat T$ for a bounded operator $T$ on $\ell^p$?
\end{question}

\begin{question}
For which separable Banach spaces $X$ is every completely distributive subspace lattice on $X$ equal to $\Lat T_1\cap\dots\cap\Lat T_k$ for finitely many bounded operators $T_1,\dots,T_k$? Is this true for $c_0$?
\end{question}

By Theorem~\ref{thmQ} and Theorem~\ref{thmL} it is true if $X$ is quasi-reflexive, and it is false if $X$ contains a subspace isomorphic to $\ell^1$.

We finally consider commutative subspace lattices. In the following proposition we identify a closed subspace of a Hilbert space with the orthogonal projection onto it.

\begin{proposition}\label{prop:commutative}
Let $T$ be a compact operator on a separable Hilbert space such that $\LL=\Lat T$ is a commutative subspace lattice. Then $\LL$ is compact in the strong operator topology. If $\LL$ is generated by finitely many nests, then $\LL$ is completely distributive.
\end{proposition}

\begin{proof}
On the set of all projections the strong operator topology is metrizable, and $\LL$ is closed in this topology. Let $(P_n)$ be a sequence in $\LL$. After passing to a subsequence we may assume that $P_n$ converges to some operator $A$ in the weak operator topology. We have $0\le A\le1$. For every vector $x$ the sequence $(P_nx)$ converges weakly to $Ax$, and since $T$ is compact, $TP_nx$ converges to $TAx$ in norm. So $TP_n=P_nTP_n$ implies $TA=ATA$, that is, $(1-A)TA=0$. Let $E$ be the closure of the range of $A$, and let $F$ be the kernel of $1-A$. Then $F\subseteq E$ and $TE\subseteq F$. So all closed subspaces between $F$ and $E$ belong to $\LL$. Since $\LL$ is commutative, $\dim(E/F)\le1$. Suppose that $\dim(E/F)=1$, and let $e\in E$ be a unit vector that is orthogonal to $F$. Then $Ae=ae$ with $0<a<1$. The projections $P_n$ commute with the projections onto $E$ and $F$. So $P_ne\in\{0,e\}$, and $\ip{P_ne}e\in\{0,1\}$ does not converge to $a$, a contradiction. Hence $E=F$, and $A$ is a projection. Then $\|P_nx-Ax\|^2=\ip{P_nx}x-2\,\mathrm{Re}\ip{P_nx}{Ax}+\ip{Ax}x$ converges to $0$ for all $x$. So every sequence in $\LL$ has a subsequence that converges in the strong operator topology.

Davidson and Pitts \cite{DP90} proved that a commutative subspace lattice that is generated by finitely many nests is completely distributive if and only if it is compact in the strong operator topology.
\end{proof}

The first statement also follows from a theorem of Wagner \cite{Wag87}: a commutative subspace lattice $\LL$ on a separable Hilbert space is compact in the strong operator topology if for all $Q<P$ in $\LL$ there is a compact operator $K$ that leaves all elements of $\LL$ invariant and satisfies $(P-Q)K(P-Q)\ne0$. In the situation of the proposition we can take $K=T$ if the dimension of the range of $P-Q$ is at least $2$, and $K=P-Q$ if it is $1$.

So Theorem~\ref{thmD} describes all lattices $\Lat T$ of compact operators $T$ on separable Hilbert spaces that are commutative and generated by finitely many nests. For the other commutative lattices $\Lat T$ of compact operators $T$ we do not know whether they are always completely distributive. There are commutative subspace lattices $\LL$ on separable Hilbert spaces for which $0$ is the only compact operator that leaves all elements of $\LL$ invariant \cite{Fro83}. The existence of nonzero compact operators with this property was studied by Froelich \cite{Fro88}.

\begin{question}
Is there a commutative subspace lattice $\LL$ on a separable Hilbert space that is not completely distributive and that is equal to $\Lat T$ for a compact operator $T$? If so, which lattices have this property?
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}